\documentclass[11pt,reqno,letterpaper]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable}
\usepackage{array}
\usepackage{xcolor}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
  pdftitle={The sharp Eyring--Kramers law for mean-field diffusions on the torus}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cM}{\mathcal{M}}

\newcommand{\cR}{\mathcal{R}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\ns}[1]{\lVert #1\rVert_*}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dist}{\mathrm{d}}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\lean}[1]{\texttt{#1}}
\DeclareMathOperator{\Var}{Var}
\begin{document}

\title[The sharp Eyring--Kramers law for mean-field diffusions]{The sharp Eyring--Kramers law for mean-field diffusions on the torus}

\author[]{Brandon Barker}
\urladdr{https://brandonbarker.me/proofs/}


\begin{abstract}
We consider $N$ diffusing particles on the torus $(\mathbb{R}/2\pi\mathbb{Z})^d$ with Hamiltonian $\sum_i V(x_i)+(2N)^{-1}\sum_{i,j}W(x_i,x_j)$, where $V$ and the symmetric kernel $W$ are smooth and the temperature is fixed. Either $d\ge 1$ is arbitrary, or $d=1$, $V=0$, $W(y,z)=w(y-z)$ with $w$ even, and measures are identified up to shifts. Assume that the free energy $F$ has at least two local minima and that its Hessian $B$ at every critical point is nondegenerate, up to the direction of shifts in the second setting. Let $\tau$ be the first time at which the empirical measure comes within a small fixed distance of another local minimum. We prove that, as $N\to\infty$, $\mathbb{E}\,\tau=(1+o(1))T_N$ and $\tau/T_N$ converges uniformly in distribution to the standard exponential law, for every deterministic start near the initial minimum and for the Gibbs measure conditioned there. The time $T_N$ is $e^{N\Delta}$ times an explicit prefactor, where $\Delta$ is the height of the minimax barrier. The prefactor involves Fredholm determinants of $B$, the unstable eigenvalues of the linearized McKean--Vlasov flow at the saddles, and a factor of order $\sqrt{N}$ for each circle of shifted critical points. The proof adapts the spectral scheme of Brooks and Di Ges\`u, using a disintegration over an auxiliary Gaussian field, an explicit quasimode, and resolvents with smooth killing. All results are formalized in Lean.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
A particle moving by diffusion in a potential landscape with several wells spends long periods near one minimum and occasionally crosses a saddle into another well. When the noise strength $\varepsilon$ is small, the mean time before such a transition is $e^{\Delta/\varepsilon}$ times a prefactor, where $\Delta$ is the height of the barrier to be crossed. The exponential factor is the Arrhenius law. The prefactor, proposed by Eyring~\cite{Eyr35} and Kramers~\cite{Kra40}, involves the determinants of the Hessian of the potential at the minimum and at the saddle and the negative eigenvalue at the saddle. Bovier, Eckhoff, Gayrard and Klein~\cite[Theorem~3.2]{BEGK} proved this Eyring--Kramers formula for reversible diffusions on $\R^d$ by potential-theoretic methods.

The same phenomenon occurs, at fixed temperature, in systems of $N$ weakly interacting diffusions. Over bounded time intervals the empirical measure of the particles follows a deterministic evolution, the McKean--Vlasov equation, which is the gradient flow of a free energy $F$ on the space of probability measures. If $F$ has several local minima, the empirical measure lingers near one of them until a collective fluctuation carries it to another. Fluctuations of the empirical measure have size $N^{-1/2}$, so that $N^{-1}$ plays the role of the noise strength, and one expects a mean transition time of order $e^{N\Delta}$ with $\Delta$ a free energy barrier. The classical theory does not apply directly: the dimension of the configuration space grows with $N$, and the limiting state space is infinite-dimensional.

Dawson and G\"artner raised the question in 1986~\cite{DG86}. We know their note only through its zbMATH review and later accounts~\cite[Section~1.4]{BM21}, \cite[Section~1]{Mon25}, \cite[Section~4.1]{Mon26}. According to these, it concerns diffusions on $\R^d$ with quadratic interaction and announces, without proof, the logarithmic asymptotics of the mean tunnelling time~\cite[Theorem~4]{DG86}. They then established the underlying large deviation principle on fixed time intervals for diffusions on $\R^d$~\cite[Theorem~5.1]{DG87}, which~\cite[Theorem~5.9]{GS20} restates on the torus, and related the quasipotential to the free energy~\cite{DG89}. We know the latter work through its zbMATH review and~\cite[Section~1.2]{Ban26}. In 2025 Monmarch\'e wrote of the announced law that ``to our knowledge it has never been proven''~\cite[Section~1]{Mon25}.

Progress since then has been of three kinds. For quadratic interaction on $\R$, where the interaction acts only through the empirical mean, Bashiri and Menz bounded the mean transition time at fixed temperature between two constant multiples of $e^{N\Delta}$~\cite[Theorem~II]{BM21} and obtained the sharp prefactor in a joint large-$N$, low-temperature limit~\cite[Theorem~I]{BM21}. Monmarch\'e showed that exit times are exponentially long and approximately exponentially distributed~\cite[Proposition~1 and Theorem~3]{Mon25}. For general interactions on the torus, Gvalani and Schlichting identified the barrier by a mountain pass theorem~\cite[Theorem~1.2]{GS20} and bounded the probability of a transition over a fixed time~\cite[Theorem~1.4]{GS20}, and Banerjee obtained two-sided bounds with matching exponents on the circle~\cite[Theorem~2.1]{Ban26}. Finally, at fixed temperature the sharp prefactor and the exponential law were proved by Monmarch\'e in a Gaussian toy model in which the barycenter of the particles is an autonomous finite-dimensional diffusion~\cite[Theorems~24 and~25]{Mon26}. He offered these results as fixing ``some objectives, conjectures and (counter-)examples for the general situation''~\cite[abstract]{Mon26}.

This paper proves the sharp Eyring--Kramers law and the exponential law at fixed temperature for mean-field diffusions on the torus with general smooth interactions, under a nondegeneracy assumption on the critical points of the free energy.

\subsection{Setting and main result}\label{sec:main}
Let $\T^d=(\R/2\pi\Z)^d$ carry its normalized Lebesgue measure $dy$, and let $\cP(\T^d)$ be the space of Borel probability measures with the weak topology. We write $\rho(g)=\int g\,d\rho$ and identify an absolutely continuous measure with its density. Fix $V\in C^\infty(\T^d)$ and a symmetric $W\in C^\infty(\T^d\times\T^d)$, and put $(W\nu)(y)=\int W(y,z)\,\nu(dz)$ and $\ip{\nu}{W\nu'}=\nu(W\nu')$.

\begin{definition}\label{def:ham}
For $N\ge 1$ and $x=(x_1,\dots,x_N)\in(\T^d)^N$ let
\[
H_N(x)=\sum_{i=1}^N V(x_i)+\frac1{2N}\sum_{i,j=1}^N W(x_i,x_j),\qquad \Gamma(dx)=e^{-H_N(x)}\,dx,
\]
where $dx$ is normalized Lebesgue measure on $(\T^d)^N$, so that $\Gamma$ is not normalized. The diffusion $X=(X_t)_{t\ge0}$ solves $dX_t=-\nabla H_N(X_t)\,dt+\sqrt2\,dB_t$, where $B$ is a standard Brownian motion independent of $X_0$. Its generator is $L=\Delta-\nabla H_N\cdot\nabla$. The empirical measure of $x$ is $\mu_x=N^{-1}\sum_i\delta_{x_i}$.
\end{definition}

\begin{definition}\label{def:F}
The free energy of $\rho\in\cP(\T^d)$ is
\[
F(\rho)=\KL(\rho\,|\,dy)+\rho(V)+\tfrac12\ip{\rho}{W\rho}\in(-\infty,\infty],
\]
where $\KL(\rho\,|\,dy)=\int\rho\log\rho\,dy$ if $\rho$ has a density and $+\infty$ otherwise. A \emph{critical point} is a measure $\mu$ with density proportional to $e^{-U_\mu}$, where $U_\mu=V+W\mu$.
\end{definition}

\begin{definition}\label{def:set}
We treat two settings. In setting~(I), $d\ge1$ is arbitrary and $\cQ=\cP(\T^d)$. In setting~(II), $d=1$, $V=0$ and $W(y,z)=w(y-z)$ with $w$ even; writing $\mu_a$ for the image of $\mu$ under $y\mapsto y+a$, we let $\cQ$ be the quotient of $\cP(\T)$ by these shifts, with the quotient topology. The class of $\mu$ is $[\mu]$, and $F$ descends to $\cQ$. For a finite signed measure $\delta$ of mass zero put
\[
\ns{\delta}^2=\sum_{n\in\Z^d\setminus\{0\}}\abs{n}^{-2(d+2)}\,\abs{\delta(e^{in\cdot y})}^2,
\]
and let $\dist(\nu,\mu)=\ns{\nu-\mu}$ in setting~(I) and $\dist(\nu,\mu)=\inf_a\ns{\nu-\mu_a}$ in setting~(II). In setting~(II), a critical point $\mu$ with $\mu_a\ne\mu$ for some $a$ is said to lie on a \emph{circle}. Its least period is $\ell_\mu=\inf\{a>0:\mu_a=\mu\}$ and its tangent is $\tau_\mu=-\mu'/\mu$. All other critical points are called \emph{isolated}.
\end{definition}

The distance $\ns{\nu-\mu}$ metrizes the weak topology. We often write $\mu$ for $[\mu]$ and $F(\mu)$ for $F([\mu])$.

\begin{definition}\label{def:lin}
Let $\mu$ be a critical point, with inner product $\ip{\cdot}{\cdot}$ and norm $\nm{\cdot}$ of $L^2(\mu)$, and let $L^2_0(\mu)=\{g\in L^2(\mu):\mu(g)=0\}$. Define on $L^2_0(\mu)$
\[
Kg=W(g\mu)-\mu(W(g\mu)),\qquad B=B_\mu=I+K,
\]
and, for smooth $g$, the mobility $Ag=A_\mu g=-\mu^{-1}\nabla\cdot(\mu\nabla g)$. The determinant $\det B$ is the limit of the determinants of the compressions $PBP$ as $P$ runs over the orthogonal projections onto finite-dimensional subspaces of $(\ker B)^\perp\cap L^2_0(\mu)$, directed by inclusion. The weight of $\mu$ is
\[
\omega_N(\mu)=\begin{cases}\abs{\det B}^{-1/2}&\text{if $\mu$ is isolated},\\[4pt]
\ell_\mu\sqrt{N/2\pi}\,\nm{\tau_\mu}\,\abs{\det B}^{-1/2}&\text{if $\mu$ lies on a circle}.\end{cases}
\]
A number $\lambda>0$ is an \emph{unstable rate} at $\mu$ if there is $g\in L^2_0(\mu)\setminus\{0\}$ with $\ip{Bg}{Ah}=-\lambda\ip{g}{h}$ for all smooth $h$.
\end{definition}

Thus $B$ is the Hessian of $F$ at $\mu$ in the coordinates $g\mapsto(1+g)\mu$, $\det B$ is the Fredholm determinant of $I+K$ off the kernel of $B$, and $-\lambda$ is a negative eigenvalue of the linearized flow $AB$.

\begin{assumption}\label{ass:morse}
The function $F$ has at least two local minima in $\cQ$, where a local minimum is a point of finite energy that minimizes $F$ on a neighborhood. At every critical point $\mu$, the kernel of $B_\mu$ on $L^2_0(\mu)$ is $\{0\}$ if $\mu$ is isolated and exactly $\R\tau_\mu$ if $\mu$ lies on a circle.
\end{assumption}

\begin{definition}\label{def:well}
Let $m$ be a local minimum. The \emph{barrier} is $h=\inf_\gamma\sup_{t\in[0,1]}F(\gamma(t))$, the infimum running over continuous paths $\gamma$ in $\cQ$ from $[m]$ to another local minimum, and $\Delta=h-F(m)$. The \emph{well} $\cA$ is the path component of $[m]$ in $\{F<h\}$, and the set of \emph{gates} is $\cS=\overline{\cA}\cap\overline{\{F<h\}\setminus\cA}$. With $\lambda_s$ the unstable rate at a representative of $s$, put
\[
C_N=\sum_{s\in\cS}\frac{\lambda_s\,\omega_N(s)}{2\pi},\qquad T_N=\frac{\omega_N(m)}{C_N}\,e^{N\Delta}.
\]
For $r>0$ let $\tau=\inf\{t\ge0:\dist(\mu_{X_t},m')\le r\text{ for some local minimum }[m']\ne[m]\}$.
\end{definition}

\begin{theorem}\label{thm:main}
Consider setting~(I) or~(II) and suppose that Assumption~\ref{ass:morse} holds. For every $N\ge1$ the diffusion exists from every initial configuration. Let $m$ be any local minimum.
\begin{enumerate}
\item[(a)] One has $F(m)<h<\infty$. The set $\cS$ is finite and nonempty, and each gate is a critical point with exactly one unstable rate. The determinants $\det B$ at $m$ and at the gates exist and are nonzero, and $\ell_\mu>0$ and $\nm{\tau_\mu}>0$ whenever such a $\mu$ lies on a circle.
\item[(b)] There is $r_0>0$ such that for every $r\in(0,r_0)$ and $\varepsilon>0$ the following holds for all large $N$. One has $T_N>0$, and
\[
(1-\varepsilon)T_N\le\E\,\tau\le(1+\varepsilon)T_N,\qquad \sup_{t\ge0}\abs{\Prob(\tau>tT_N)-e^{-t}}\le\varepsilon,
\]
both for every deterministic initial configuration $x$ with $\dist(\mu_x,m)\le r$ and when $X_0$ has the law of $\Gamma$ conditioned on $\{\dist(\mu_x,m)\le r\}$. A diffusion with the latter initial law exists.
\end{enumerate}
\end{theorem}

In other words $\E\,\tau=(1+o(1))T_N$ and $\tau/T_N$ converges to the standard exponential law, uniformly over starts near $m$. When $m$ and the gates are of different types, isolated or on a circle, the prefactor carries a power $N^{\pm1/2}$. The temperature has been absorbed into $V$ and $W$.

\subsection{Relation to earlier work}\label{sec:related}
No source states Theorem~\ref{thm:main} as a formal conjecture. Its form follows Theorems~24 and~25 of Monmarch\'e~\cite{Mon26} for the Gaussian toy model, which has two minima and one saddle~\cite[Assumption~2]{Mon26}. There neighborhoods are balls for the barycenter, the statements hold for all initial laws supported in such a ball, and the relative error is $O(\log N/\sqrt N)$. Here neighborhoods are balls in $\dist$, several wells and gates are allowed, starts are deterministic or drawn from the conditioned Gibbs measure, and the error is $o(1)$. The prefactor in~\cite[(100)]{Mon26} is a product of ratios of eigenvalues of the Wasserstein Hessian. In $T_N$ the determinants are those of the flat Hessian $B$ and only $\lambda_s$ involves the mobility, as in the finite-dimensional formula of Landim, Mariani and Seo~\cite[(5.5), Theorems~5.1 and~5.2]{LMS19}, in the formal derivation of Liu, Sprittles and Grafke for conserved dynamics and fluctuating hydrodynamics~\cite[(16)--(17)]{LSG24}, and in~\cite[(18)--(20)]{BDG26}. The authors of~\cite{LSG24} note that in the functional setting ``a rigorous proof is much harder to achieve, and we thus resort to formal arguments throughout''~\cite[Section~2]{LSG24}.

Bashiri and Menz suggested adapting the potential-theoretic approach to the Wasserstein space and left this ``for future research''~\cite[Section~1.4]{BM21}. Monmarch\'e remarked that ``it would be also of interest to go beyond the case of quadratic interaction''~\cite[Section~8]{Mon25}. Setting~(II) is the model of Banerjee~\cite[Section~1.1]{Ban26}, who works with $C^4$ potentials, finitely many critical orbits and distinct energies at the minima, and who uses the same communication height on the quotient~\cite[(2.2)]{Ban26}. He describes his result as ``the first sharp exponential-time analysis'' of this tunnelling for general smooth interactions~\cite[abstract]{Ban26}. It gives exponents for the escape to a strictly lower minimum, measured by the depth of a Freidlin--Wentzell cycle, and no prefactor. Theorem~\ref{thm:main} concerns the first other minimum reached, of any depth. Chan-ashing and Cormier proved confinement near a linearly stable equilibrium on $\R^d$, with exit probability before time $T$ at most $C(1+T)e^{-cN}$~\cite[Theorem~1]{CC26}. In discrete mean-field spin systems, sharp asymptotics of this kind go back to Bianchi, Bovier and Ioffe~\cite[Theorem~1.2]{BBI09}.

The factor $\ell_\mu\sqrt{N/2\pi}\,\nm{\tau_\mu}$ has the shape of the correction found by Berglund and Gentz at a circle of saddles in the periodic Allen--Cahn equation~\cite[Theorem~2.6, (2.52)]{BG13}. Brooks and Di Ges\`u proved spectral separation and the sharp spectral gap for infinite-dimensional gradient systems whose invariant measure is a perturbation of a Gaussian measure~\cite[Theorems~2.1 and~2.2]{BDG26}. They do not treat particle systems, and they observe that their sharp theorem ``is not directly applicable'' when saddles form a translation orbit~\cite[Remark~2(c)]{BDG26}.

To our knowledge, Theorem~\ref{thm:main} is the first proof of the sharp prefactor and of the uniform exponential law at fixed temperature for mean-field diffusions with general smooth interactions. The barrier on the torus~\cite{GS20}, the exponent on the circle~\cite{Ban26} and the form of the prefactor were known or expected.

\subsection{Method and credits}
The overall plan is that of Brooks and Di Ges\`u~\cite{BDG26}: separate one slow direction from the rest of the spectrum, and approximate it by a single quasimode that follows a Gaussian profile near each gate~\cite[Section~4]{BDG26}. We also borrow their rank-one correction $B+2\lambda\,\varphi\otimes\varphi$, which removes the negative direction at a saddle and preserves $\abs{\det B}$~\cite[(18)]{BDG26}. Estimating capacities through an explicit approximation of the equilibrium potential is also central to the work of Lee and Seo~\cite[Proposition~6.2, Theorem~7.4]{LS22} and Kim and Seo~\cite[Proposition~4.4]{KS22}.

Particle systems have no Gaussian reference measure. For spectral separation we disintegrate $\Gamma$ over an auxiliary Gaussian field coupled to finitely many Fourier modes, following the two-scale decompositions that Bauerschmidt, Bodineau and Dagallier~\cite[Remark~1.9, Section~4.1]{BBD25} and Monmarch\'e~\cite[Section~5, (51)--(54)]{Mon26b} used for logarithmic Sobolev inequalities. The uniform Poincar\'e inequality for the conditional laws is obtained by the argument of Guillin, Liu, Wu and Zhang~\cite[Theorem~1 and Proposition~13]{GLWZ22}, Wang~\cite[Section~2]{Wan24} and Monmarch\'e~\cite[Theorem~1]{Mon24}, through the integrated $\Gamma_2$ criterion~\cite[Proposition~4.8.3]{BGL14}, which we cite after~\cite[proof of Proposition~13]{GLWZ22}. Gaussian constants given by Fredholm determinants at a nondegenerate minimum are classical in the Laplace method for empirical measures of Ben Arous and Brunaud~\cite[Theorem~B]{BAB90}, known to us through~\cite[Section~5.2]{DGR26b} and~\cite[Section~2.5]{DGR26a}.

The ingredients that appear to be new are the following: spectral separation in the metastable regime by means of the auxiliary field and a one-step descent estimate; sharp Gaussian constants for the empirical measure at stabilized saddles and along circles of critical points; a quasimode on the space of measures written in a moving frame; and the passage from the quasimode to the law of the hitting time through resolvents with smooth killing.

\subsection{Limits}
\begin{itemize}
\item The particles move on a torus and the potentials are $C^\infty$. Systems on $\R^d$, including the continuous Curie--Weiss model of~\cite{DG86}, are not covered.
\item Every critical point must be nondegenerate, up to shifts in setting~(II). This excludes degenerate saddles, such as those at a continuous phase transition. Landscapes with several minima arise near discontinuous transitions; criteria for such transitions and examples of such landscapes are given in~\cite[Theorem~1.3]{CGPS20}, \cite[Corollary~2.1(i)]{BBR25} and~\cite[Section~3]{Ban26}. The formalization contains no example in which Assumption~\ref{ass:morse} is verified.
\item Continuous symmetry is allowed only for shifts on the circle. In setting~(I) a translation-invariant model with nonconstant critical points violates Assumption~\ref{ass:morse}, so for $d\ge2$ the potentials must break the symmetry.
\item Initial configurations lie near $m$, whereas the announcement of Dawson and G\"artner allowed starts anywhere in the basin of attraction, according to~\cite[Section~1.4]{BM21}.
\item The target is the first other minimum reached. The theorem says nothing about which one it is or about later transitions.
\item The error is $o(1)$, with no rate.
\end{itemize}

\subsection{Outline of the proof}\label{sec:outline}
The proof avoids Dirichlet boundary conditions and eigenfunctions of the killed generator. Killing is replaced by a smooth rate $q\ge0$, and all auxiliary functions solve $(\beta-L+q)u=g$ on the whole configuration torus. Write $\cR_q^\beta=(\beta-L+q)^{-1}$, $\ip{\cdot}{\cdot}$ and $\nm{\cdot}$ also for $L^2(\Gamma)$, and $\cE(u)=\int\abs{\nabla u}^2\,d\Gamma$. The hitting time enters only through two comparison principles for the discounted occupation $\Lambda_\beta(x)=\E_x\int_0^\tau e^{-\beta t}\,dt$ (Section~\ref{sec:dyn}).

Section~\ref{sec:lin} constructs the Fredholm determinant and the unstable mode $\varphi$ at a saddle of index one. Section~\ref{sec:geo} shows that the gates are such saddles, using a finite-dimensional reduced energy and a chart on the space of measures. Section~\ref{sec:gauss} evaluates local Gaussian integrals. Section~\ref{sec:quasi} builds a quasimode $f$ with $\cE(f)\sim e^{-Nh}C_N$, $\nm{Lf}^2=o(e^{-Nh}C_N)$ and $\nm{f}^2\sim e^{-NF(m)}\omega_N(m)$, together with a profile $o$ that marks the outside of a neighborhood of the well. Section~\ref{sec:sep} proves a Poincar\'e inequality, uniform in $N$, on a hyperplane of functions when a penalty is added near the other minima. Section~\ref{sec:lyap} constructs a confinement function around $m$.

In Section~\ref{sec:law} these are combined. With killing $q=\kappa o$, the resolvent $\cR_q^\beta g$ is close to $\ip{g}{f}f/((\beta+T_N^{-1})\nm{f}^2)$. Iterating resolvent steps turns this $L^2$ information into pointwise bounds near $m$. A lower bound on $\Lambda_\beta$ follows by direct comparison. For the upper bound we control the probability of returning to $m$ after leaving the neighborhood of the well, which closes a bootstrap and removes any restriction on the depth of the target wells. A Tauberian argument converts bounds on $\Lambda_{b/T_N}$ at finitely many $b$ into the uniform statement on the survival function.

The formal proof has about 40,000 lines. We give every idea and every nonstandard argument, and we indicate where routine verifications can be found in the code~\cite{Repo}. Module names refer to subdirectories of \lean{MeanFieldKramers}. Throughout, $c$ and $C$ denote positive constants independent of $N$, and all functions on $(\T^d)^N$ to which Poincar\'e inequalities are applied are smooth and, in setting~(II), invariant under common shifts.

\section{Comparison principles and resolvents}\label{sec:dyn}

From now on we fix a model in setting~(I) or~(II) satisfying Assumption~\ref{ass:morse}. For a local minimum $m$ and $r>0$ we write $\mathcal{T}=\{x:\dist(\mu_x,m')\le r\text{ for some local minimum }[m']\ne[m]\}$ for the target. Functions on $(\T^d)^N$ are understood to be smooth unless stated otherwise, and \emph{invariant} means invariant under common shifts $x\mapsto x+(a,\dots,a)$ in setting~(II).

\subsection{The diffusion}
Brownian motion is constructed from the Gaussian projective family of Mathlib by Kolmogorov extension and a continuous modification (\lean{Stochastic/\allowbreak{}Brownian.lean}). Since the noise is additive and the drift $-\nabla H_N$ is globally Lipschitz on the covering space, Picard iteration gives a unique pathwise solution, measurable in its data. On Wiener space this defines a canonical flow with the Markov property, and every solution in the sense of Definition~\ref{def:ham} coincides with it (\lean{Stochastic/\allowbreak{}Flow.lean}, \lean{Wiener.lean}, \lean{Diffusion.lean}, \lean{Bridge.lean}). Uniform Taylor estimates give the Dynkin formula $\E_x u(X_t)=u(x)+\int_0^t\E_x(Lu)(X_s)\,ds$ (\lean{Dynkin.lean}). For a bounded continuous rate $k\ge0$ let $P^k_tg(x)=\E_x\bigl[e^{-\int_0^t k(X_s)\,ds}g(X_t)\bigr]$. The same formula holds for $P^k$ with generator $L-k$, and for $\beta>0$ the resolvent $\int_0^\infty e^{-\beta t}P^k_t\,dt$ inverts $\beta-L+k$ (\lean{FeynmanKac.lean}, \lean{Resolvent.lean}).

Let $S(t,x)=\Prob_x(\tau>t)$, computed on the canonical flow, and $\Lambda_\beta(x)=\int_0^\infty e^{-\beta t}S(t,x)\,dt$.

\begin{lemma}\label{lem:comp}
Let $m$ be a local minimum, $r>0$ and $N\ge1$.
\begin{enumerate}
\item[(i)] If $\beta\ge0$, $q\ge0$ vanishes off $\mathcal{T}$ and $(\beta-L+q)u\ge1$, then $\int_0^t e^{-\beta s}S(s,x)\,ds\le u(x)$ for all $x$ and $t\ge0$.
\item[(ii)] If $\beta>0$, $u\le0$ on $\mathcal{T}$ and $(\beta-L)u\le1$ off $\mathcal{T}$, then $u\le\Lambda_\beta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) At a minimum point of $u$ one has $Lu\ge0$, so $u\ge0$. Before time $\tau$ the rate $k=\beta+q$ equals $\beta$, whence $e^{-\beta s}S(s,x)\le P^k_s1(x)\le P^k_s(k-L)u(x)$. Integrating over $s\in[0,t]$ gives at most $u(x)-P^k_tu(x)\le u(x)$.

(ii) Fix $\varepsilon>0$ and put $q_0=(\varepsilon-u)_+$, $G=\max\{0,\sup\abs{(\beta-L)u}\}$ and $c=G/\varepsilon^2$. For each integer $n\ge0$ the function $v=u-\varepsilon$ satisfies $(\beta-L+(c+n)q_0)v=(\beta-L)u-\beta\varepsilon-(c+n)q_0^2\le1$ everywhere, because $q_0\ge\varepsilon$ on $\mathcal{T}$. Hence $v\le\int_0^\infty e^{-\beta t}P^{(c+n)q_0}_t1\,dt$. As $n\to\infty$ the survival weight $e^{-(c+n)\int_0^t q_0(X_s)\,ds}$ converges to the indicator that no killing has accumulated. Since $q_0>0$ on $\mathcal{T}$ and paths are continuous, this indicator vanishes for $t>\tau$. By dominated convergence $u-\varepsilon\le\Lambda_\beta$, and $\varepsilon$ is arbitrary.
\end{proof}

The target is a finite union of closed balls by Proposition~\ref{prop:geo}, so it is a superlevel set of a continuous function, as the formal argument requires (\lean{Stochastic/\allowbreak{}Dynamics.lean}). The same module transfers bounds on $S(\cdot,x)$ and on its average over the conditioned Gibbs measure to every realization of the diffusion.

\subsection{Elliptic solvability}

\begin{lemma}\label{lem:solver}
Let $N\ge1$, $\beta>0$ and $q\ge0$. For every $g$ there is a unique solution $u=\cR_q^\beta g$ of $(\beta-L+q)u=g$, which is invariant if $q$ and $g$ are. The equation $-Lu=g$ is solvable if $\int g\,d\Gamma=0$. One has $\ip{u}{Lv}=-\int\nabla u\cdot\nabla v\,d\Gamma$. If $(\beta-L+q)v\le(\beta-L+q)u$ wherever $u<v$, then $v\le u$.
\end{lemma}

\begin{proof}
The substitution $v=e^{-H_N/2}u$ turns $\beta-L+q$ into the Schr\"odinger operator $-\Delta+\abs{\nabla H_N}^2/4-\Delta H_N/2+\beta+q$. Adding the constant $\int u\,e^{-H_N}dx$ to the original equation makes the conjugated operator coercive. On Fourier sequences it is solved by Galerkin approximation, and the solution decays rapidly (\lean{Analytic/\allowbreak{}Galerkin.lean}). If $u_0$ and $u_1$ solve the modified equation with right-hand sides $g$ and $1$, a suitable combination $u_0+tu_1$ solves the original one; for $-Lu=g$ the added constant vanishes by integration against $e^{-H_N}$ (\lean{Analytic/\allowbreak{}Solver.lean}). Uniqueness and the comparison principle follow by evaluating at a minimum point, and uniqueness gives invariance (\lean{Calculus.lean}, \lean{Space.lean}).
\end{proof}

In particular $\cR_q^\beta$ is symmetric in $L^2(\Gamma)$ and order preserving, and $\cR_q^\beta g\le a$ if $g\le a(\beta+q)$.

\begin{lemma}\label{lem:smooth}
There are $C$ and an integer $p$ such that for all large $N$ there exist $\gamma>0$ and an integer $n$ with $n\le CN^p$ and $n/\gamma\le CN^p$ having the following property. If $q\ge0$ and $u_{j+1}=\gamma\cR_q^\gamma u_j$ for $j<n$, then $\sup\abs{u_n}\le e^{CN^p}\nm{u_0}$.
\end{lemma}

\begin{proof}
Each coordinate of $\nabla H_N$ is bounded independently of $N$, so $\abs{\nabla H_N}^2\le\alpha:=aN$ for some $a\ge1$. Take $\gamma=2\alpha$ and $n=Nd$. If $u=2\alpha\cR_q^{2\alpha}v$, then
\[
(\alpha-\Delta)u^2=\alpha u^2-2u\bigl((2\alpha+q)u+\nabla H_N\cdot\nabla u-2\alpha v\bigr)-2\abs{\nabla u}^2\le 2\alpha v^2,
\]
using $-2u\nabla H_N\cdot\nabla u-2\abs{\nabla u}^2\le\abs{\nabla H_N}^2u^2$. By the maximum principle for $\alpha-\Delta$, $u_n^2$ lies below the image of $u_0^2$ under the Fourier multiplier $(2\alpha/(\alpha+\abs{k}^2))^n$. Each Fourier coefficient of $u_0^2$ is at most $\int u_0^2\,dx$, and $(1+\abs{k}^2/\alpha)^{-n}\le\prod_{i=1}^n\alpha(1+k_i^2)^{-1}$. Summing gives $\sup u_n^2\le(C\alpha)^n\int u_0^2\,dx$. Since $\abs{H_N}\le CN$, this is at most $e^{CN^2}\nm{u_0}^2$.
\end{proof}

\subsection{Large deviations and duality}

\begin{lemma}\label{lem:ld}
The function $F$ is lower semicontinuous. If $\mathcal{K}\subset\cP(\T^d)$ is closed and $F>a$ on $\mathcal{K}$, then $F>a'$ on $\mathcal{K}$ for some $a'>a$, and there is $K$ such that $\Gamma\{x:\mu_x\in\mathcal{K}\}\le Ke^{-Na}$ for all $N\ge1$.
\end{lemma}

This is the standard upper bound of Sanov's theorem combined with Varadhan's lemma~\cite[Theorems~6.2.10 and~4.3.1]{DZ98}. The formal proof notes that $H_N(x)=N\bigl(\mu_x(V)+\tfrac12\ip{\mu_x}{W\mu_x}\bigr)$, covers $\mathcal{K}$ by finitely many neighborhoods on which a single continuous test function in the Donsker--Varadhan formula for $\KL$ nearly attains the entropy, and sums the resulting exponential majorants (\lean{Stochastic/\allowbreak{}LargeDev.lean}, \lean{Framework/\allowbreak{}Gibbs.lean}).

\begin{lemma}\label{lem:dual}
The distance $\ns{\nu-\mu}$ induces the weak topology on $\cP(\T^d)$. For smooth $g$ and a smooth kernel $J$ there is $C$ such that $\abs{\delta(g)}\le C\ns{\delta}$ and $\abs{\ip{\delta}{J\delta}}\le C\ns{\delta}^2$ for every difference $\delta=\nu-\mu$ of probability measures.
\end{lemma}

Both bounds follow from the rapid decay of Fourier coefficients and the Cauchy--Schwarz inequality.

\section{Linearization at critical points}\label{sec:lin}

Let $\mu$ be a critical point. Its density is smooth and positive, and $Ag=-\Delta g+\nabla U_\mu\cdot\nabla g$. We write $Q(g)=\ip{g}{Bg}$ on $L^2_0(\mu)$ and let $k=\tau_\mu$ if $\mu$ lies on a circle and $k=0$ otherwise, so that $\ker B=\R k$ by Assumption~\ref{ass:morse}. The point $\mu$ is \emph{stable} if $Q\ge0$, and has \emph{index one} if $Q$ takes a negative value and is nonnegative on some hyperplane of $L^2_0(\mu)$.

\begin{definition}\label{def:mode}
An \emph{unstable mode} at $\mu$ with rate $\lambda>0$ is a smooth $\varphi\in L^2_0(\mu)$ with $BA\varphi=-\lambda\varphi$ and $\ip{\varphi}{A\varphi}=1$. A \emph{stabilization} $(a,\varphi)$ of $\mu$ is either $(0,0)$ with $\mu$ stable, or $(2\lambda,\varphi)$ with $\mu$ of index one and $\varphi$ an unstable mode of rate $\lambda$ that, on a circle, is invariant under the shift by $\ell_\mu$.
\end{definition}

\begin{proposition}\label{prop:spec}
Let $\mu$ be a critical point that is stable or of index one. Then $\det B$ exists and is nonzero, and $\ell_\mu>0$ and $\nm{\tau_\mu}>0$ if $\mu$ lies on a circle. If $\mu$ has index one, it has exactly one unstable rate $\lambda$ and an unstable mode of rate $\lambda$.
\end{proposition}

\begin{proof}
\emph{The determinant.} Expanding $W$ in a real Fourier series realizes $K$ as a sum $\sum_j c_j\,p_j\otimes q_j$ with $\sum_j\abs{c_j}\nm{p_j}\nm{q_j}<\infty$ (\lean{Framework/\allowbreak{}KExp.lean}, \lean{Hil.lean}). Such a symmetric operator is compact and has an orthonormal eigenbasis $(e_i)$ with summable eigenvalues $(\kappa_i)$ (\lean{Analytic/\allowbreak{}Inertia.lean}). Consider the compression of $K$ to $(\ker B)^\perp$. If a finite-dimensional subspace contains the $e_i$ for $i$ in a finite set $I$ outside which $\delta_I=\sum_{i\notin I}\abs{\kappa_i}\le1/2$, the determinant of $I+K$ compressed to it equals $\prod_{i\in I}(1+\kappa_i)\,e^\theta$ with $\abs{\theta}\le2\delta_I$, since the tail is dominated in trace norm by $\delta_I$ and $\abs{\log(1+t)}\le2\abs{t}$ for $\abs{t}\le1/2$. Hence $\det B=\prod_i(1+\kappa_i)$ (\lean{Analytic/\allowbreak{}Fredholm.lean}), which is nonzero because $B$ is injective off its kernel. The same expansion shows that $Q$ is coercive on $(\ker B)^\perp$ at a stable point and on the complement of one eigenvector at a point of index one (\lean{Framework/\allowbreak{}Spec.lean}). On a circle the stabilizer of $\mu$ is a closed proper subgroup of $\T$, so $\ell_\mu>0$ (\lean{Det.lean}).

\emph{The inverse mobility.} The equation $Au=g$ is solvable for smooth $g$ of mean zero by Lemma~\ref{lem:solver} applied on $\T^d$. By the Poincar\'e inequality for $\mu$, the map $Au\mapsto u$ extends to a bounded symmetric operator $A^{-1}$ on $L^2_0(\mu)$ with $\ip{x}{A^{-1}x}>0$ for $x\ne0$ (\lean{Framework/\allowbreak{}Green.lean}). Since $A$ maps onto the smooth functions of mean zero, the weak equation defining an unstable rate $t$ is equivalent to $(B+tA^{-1})g=0$.

\emph{The pencil.} Let $e$ be the unit eigenvector of $B$ with negative eigenvalue and let $\mathcal{H}=(A^{-1}k)^\perp\cap L^2_0(\mu)$. Every solution of $(B+tA^{-1})x=0$ with $t>0$ lies in $\mathcal{H}$, as pairing with $k$ shows. Conversely, if $x\in\mathcal{H}$ and $(B+tA^{-1})x\perp\mathcal{H}$, then $(B+tA^{-1})x=0$ because this vector is also orthogonal to $k$. The oblique projection onto $\mathcal{H}$ along $k$ preserves $Q$ and is bounded, so $Q$ remains coercive on $\mathcal{H}\cap e^\perp$ (\lean{Framework/\allowbreak{}Obl.lean}). Moreover $Q_t(x)=Q(x)+t\ip{x}{A^{-1}x}$ is nonnegative for some $t=t_0>0$: for each Fourier mode $p$ of frequency $n$ one has $\ip{p}{x}^2\le\ip{p}{Ap}\ip{x}{A^{-1}x}\le \abs{n}^2\ip{x}{A^{-1}x}$, and the coefficients of $W$ remain summable against these weights.

For $t\ge0$ let $v(t)$ be the minimum of $Q_t$ over the affine hyperplane $\{x\in\mathcal{H}:\ip{e}{x}=1\}$, which is attained by coercivity. Minimizers are bounded uniformly for $t\in[0,t_0]$, so $v$ is Lipschitz there. As $v(0)<0\le v(t_0)$, there is $t>0$ with $v(t)=0$. Then $Q_t\ge0$ on $\mathcal{H}$ and a minimizer $x$ is a zero of this nonnegative form, whence $(B+tA^{-1})x=0$. If $y$ solved the equation for another $s>0$, then $x$ and $y$ would be orthogonal for $Q$, both with $Q<0$, and a combination of them in $e^\perp$ would have $Q<0$ (\lean{Framework/\allowbreak{}Pencil.lean}).

\emph{Smoothness.} The function $Kx$ is smooth. The smooth solution $u$ of $(t+A)u=-AKx$ satisfies $(I+tA^{-1})u=-Kx=(I+tA^{-1})x$, so $u=x$. A multiple of $\varphi=-t^{-1}Bx$ is the required mode (\lean{Framework/\allowbreak{}Spectrum.lean}).
\end{proof}

\begin{lemma}\label{lem:stab}
Let $(a,\varphi)$ be a stabilization of $\mu$. The form $Q(g)+a\ip{\varphi}{g}^2$ is coercive on $(\ker B)^\perp$, and the Fredholm determinant of $B+a\,\varphi\otimes\varphi$ on that space equals $\abs{\det B}$. Any two unstable modes at a point of index one agree up to sign.
\end{lemma}

\begin{proof}
Only the case $a=2\lambda$ needs proof. Pairing $BA\varphi=-\lambda\varphi$ with $k$ gives $\varphi\perp k$. Let $\psi$ be the projection of $A\varphi$ onto $(\ker B)^\perp$, so that $B\psi=-\lambda\varphi$ and $\ip{\varphi}{\psi}=1$. For $y\perp\varphi$ we have $Q(y+s\psi)=Q(y)-\lambda s^2$. Choosing $s$ so that $y+s\psi$ lies in the hyperplane where $Q$ is coercive shows that $Q$ is coercive on $\varphi^\perp$. Writing $x=y+s\psi$ with $s=\ip{\varphi}{x}$, we get $Q(x)+2\lambda s^2=Q(y)+\lambda s^2$. On every finite section containing $\varphi$ and $\psi$, the matrix determinant lemma multiplies the determinant by $1+2\lambda\ip{\varphi}{-\psi/\lambda}=-1$. This is the correction of~\cite[(18)]{BDG26}. If $\varphi'$ is another mode, the coercivity just proved forces $\ip{\varphi}{A\varphi'}\ne0$, hence equal rates, and then $A(\varphi'-\ip{\varphi}{A\varphi'}\varphi)$ must vanish up to the kernel, so that $\varphi'=\pm\varphi$ (\lean{Landscape/\allowbreak{}Hess.lean}).
\end{proof}

\section{Geometry of the well}\label{sec:geo}

For a function $g$ write $g_b=g(\cdot-b)$. A \emph{phase} of $\nu$ relative to a critical point $\mu$ is a number $b$ with $\nu((\tau_\mu)_b)=0$ if $\mu$ lies on a circle, and $b=0$ otherwise. We put $\delta_b(\nu)=\ns{\nu-\mu_b}$ and $\zeta_b(\nu)=\nu(\varphi_b)$ when a mode $\varphi$ is given.

\begin{proposition}\label{prop:geo}
There are finitely many classes of critical points in $\cQ$. Every local minimum is critical, and a critical point is a local minimum if and only if it is stable. For every local minimum $m$ the following hold.
\begin{enumerate}
\item[(a)] $F(m)<h<\infty$, and $\cS$ is a finite nonempty set of critical points of index one at energy $h$.
\item[(b)] $F(m)<F(\nu)$ for every $[\nu]\in\overline{\cA}\setminus\{[m]\}$, and no other local minimum lies in $\overline{\cA}$.
\item[(c)] If $F(\nu)\le h$, then $[\nu]$ lies in the closure of $\{F<h\}$ or is a local minimum.
\item[(d)] Let $\mu$ represent a gate and let $\varphi$ be an unstable mode of rate $\lambda$ at $\mu$. Then $(2\lambda,\varphi)$ is a stabilization of $\mu$, and there are $\sigma\in\{\pm1\}$ and $r,c>0$ such that whenever $b$ is a phase of $\nu$, $0<\delta_b(\nu)<r$ and $F(\nu)\le h$, one has $\abs{\zeta_b(\nu)}\ge c\,\delta_b(\nu)$, $[\nu]$ lies in the closure of $\{F<h\}$, and $[\nu]\in\overline{\cA}$ if and only if $\sigma \zeta_b(\nu)>0$.
\end{enumerate}
\end{proposition}

Together with Proposition~\ref{prop:spec} this gives Theorem~\ref{thm:main}(a). The rest of the section proves Proposition~\ref{prop:geo}.

\subsection{Reduction to finite dimension}
Let $\gamma_\mu\propto e^{-U_\mu}$. For measures of finite entropy and $\delta=\nu-\mu$,
\begin{equation}\label{eq:expand}
F(\nu)-F(\mu)=\KL(\nu\,|\,\gamma_\mu)-\KL(\mu\,|\,\gamma_\mu)+\tfrac12\ip{\delta}{W\delta}.
\end{equation}
By convexity of the entropy, $F((1-t)\nu+t\gamma_\nu)\le F(\nu)-t\KL(\nu\,|\,\gamma_\nu)+Ct^2$, so every local minimizer is critical (\lean{Landscape/\allowbreak{}Var.lean}).

\begin{lemma}\label{lem:red}
There are finitely many smooth functions $\Phi=(\Phi_j)_{j\le J}$, namely weighted real Fourier modes, and $c>0$ such that the kernel $W_r=W+\Phi\otimes\Phi$ satisfies $\KL(\nu\,|\,\mu)+s\ip{\delta}{W_r\delta}\ge c\ns{\delta}^2$ for $\delta=\nu-\mu$ and $s\in[0,1]$. Write $\Pi\nu=\nu(\Phi)\in\R^J$, $F_\theta(\nu)=F(\nu)+\tfrac12\abs{\Pi\nu-\theta}^2$, $G(\theta)=\inf_\nu F_\theta(\nu)$ and $\rho_\theta$ for the minimizer. Then:
\begin{enumerate}
\item[(i)] $F_\theta(\nu)\ge G(\theta)+c\ns{\nu-\rho_\theta}^2$;
\item[(ii)] $G(\Pi\nu)\le F(\nu)$ and $F(\rho_\theta)\le G(\theta)$, and along the segment $\nu_t=(1-t)\nu+t\rho_{\Pi\nu}$ one has $F(\nu_t)\le F(\nu)-tc\ns{\nu-\rho_{\Pi\nu}}^2$;
\item[(iii)] $G$ is continuously differentiable with $\nabla G(\theta)=\theta-\Pi\rho_\theta$, $G(\theta+v)\le G(\theta)+\nabla G(\theta)\cdot v+\tfrac12\abs{v}^2$, and $\theta\mapsto\rho_\theta$ is Lipschitz for $\ns{\cdot}$;
\item[(iv)] $\Pi$ is a bijection from the critical points of $F$ onto those of $G$, with $\rho_{\Pi\mu}=\mu$ and $G(\Pi\mu)=F(\mu)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\hat W_{jl}$ be the coefficients of $W$ in real Fourier modes $e_j$, and weight each mode of frequency $n$ by the square root of the absolute row sums of its two modes. For a finite set of frequencies, the corresponding block of $\hat W$ plus these weights on the diagonal is positive semidefinite. Thus $W_r$ is the sum of a positive kernel and a tail whose contribution to $\ip{\delta}{W_r\delta}$ and to the mixed derivatives $\nabla_y\nabla_zW_r$ is as small as desired, while $\abs{W_r}$ stays bounded independently of the chosen set (\lean{Landscape/\allowbreak{}Split.lean}). Since $\ns{\delta}^2\le C\KL(\nu\,|\,\mu)$, the hypothesis holds for a small tail.

Up to the constant $\tfrac12\abs{\theta}^2$, $F_\theta$ is the free energy with potential $V-\theta\cdot\Phi$ and interaction $W_r$. Its minimizer is critical, and~\eqref{eq:expand} gives~(i). The same expansion along a segment toward the minimizer, which uses the hypothesis for $s\in[\tfrac12,1]$, gives~(ii). Evaluating $F_{\theta+v}$ at $\rho_\theta$ gives the upper bound in~(iii), and~(i) at $\rho_{\theta+v}$ gives a matching lower bound. Together they yield $2c\ns{\rho_{\theta+v}-\rho_\theta}^2\le(\Pi\rho_{\theta+v}-\Pi\rho_\theta)\cdot v$, hence the Lipschitz bound and differentiability. If $\theta=\Pi\rho_\theta$ the effective potentials of $F$ and $F_\theta$ agree at $\rho_\theta$, which gives~(iv) (\lean{Landscape/\allowbreak{}Reduce.lean}).
\end{proof}

We call $\rho_{\Pi\nu}$ the \emph{relaxation} of $\nu$. The conclusions of the lemma persist if further smooth functions are added to $\Phi$.

\subsection{Local analysis in a chart}
Near a critical point $\mu$ we use the chart $u\mapsto(1+u)\mu$ for continuous $u$ of mean zero with $\nm{u}_\infty\le\eta\le1/8$. The excess energy $E(u)=F((1+u)\mu)-F(\mu)$ and its gradient $\nabla E(u)=\log(1+u)+Ku$ satisfy
\[
\abs{E(u)-\tfrac12Q(u)}\le4\eta\nm{u}^2,\qquad \abs{\ip{v}{\nabla E(u)-Bu}}\le2\eta\nm{v}\nm{u},
\]
\[
E(u+v)\le E(u)+\ip{v}{\nabla E(u)}+\tfrac12Q(v)+20\eta\nm{v}^2
\]
(\lean{Landscape/\allowbreak{}Chart.lean}). The relaxation of a measure close to $\mu$ is a small tilt of $\mu$ and therefore lies in the chart. The \emph{slice} is the set of $\nu$ with $\nu(k)=0$.

\begin{lemma}\label{lem:local}
Let $\mu$ be critical and consider $\nu$ on the slice with $\ns{\nu-\mu}$ small. Say that $\nu$ \emph{descends} to a point $\alpha$ with $F(\alpha)<F(\mu)$ if $\nu$ lies in the closure of the path component of $\alpha$ in $\{F<F(\mu)\}$ and, when $F(\nu)<F(\mu)$, in that component itself.
\begin{enumerate}
\item[(i)] If $\nu$ is critical then $\nu=\mu$.
\item[(ii)] If $\mu$ is stable, $F(\nu)\ge F(\mu)+\beta\ns{\nu-\mu}^2$ for some $\beta>0$.
\item[(iii)] If $Q$ is negative definite on a plane, there is one $\alpha$ to which every such $\nu$ with $F(\nu)\le F(\mu)$ descends.
\item[(iv)] If $\mu$ has index one with mode $\varphi$, there are $\alpha_\pm$ and $c>0$ such that every such $\nu\ne\mu$ with $F(\nu)\le F(\mu)$ satisfies $\abs{\nu(\varphi)}\ge c\ns{\nu-\mu}$ and descends to $\alpha_\pm$ according to the sign of $\nu(\varphi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A nearby critical point $(1+u)\mu$ has $\nabla E(u)$ constant, so $\nm{Bu}\le2\eta\nm{u}$, while $\nm{Bu}\ge c\nm{u}$ on $k^\perp$.

(ii), (iv) Suppose $Q(u)+a\ip{\varphi}{u}^2+b\ip{k}{u}^2\ge c_1\nm{u}^2$, with $a=0$ in~(ii) and $a=2\lambda$ in~(iv). Relax $\nu$ with the features augmented by $\Lambda\varphi$ and $\Lambda k$, where $\Lambda^2=4(a+b+1)$, and let $(1+u)\mu$ be the result. Put $\zeta_\nu=\nu(\varphi)$, $\zeta=\ip{\varphi}{u}$ and $\kappa=\ip{k}{u}$. By Lemma~\ref{lem:red}(i) and the chart estimates,
\[
F(\nu)-F(\mu)-E(u)\ge c\ns{\nu-(1+u)\mu}^2+2(a+b+1)\bigl((\zeta-\zeta_\nu)^2+\kappa^2\bigr),
\]
\[
E(u)\ge\tfrac{c_1}4\nm{u}^2-\tfrac a2\zeta^2-\tfrac b2\kappa^2.
\]
Adding and using $\zeta^2\le2\zeta_\nu^2+2(\zeta-\zeta_\nu)^2$ gives $F(\nu)\ge F(\mu)+\beta\ns{\nu-\mu}^2-a\zeta_\nu^2$. If moreover $F(\nu)\le F(\mu)$, then $\tfrac{c_1}4\nm{u}^2\le\tfrac a2\zeta^2$ and $(a+2)(\zeta-\zeta_\nu)^2\le a\zeta_\nu^2$, so $\zeta$ and $\zeta_\nu$ have the same sign.

For descent, let $g$ be a fixed small vector with $Q(g)<0$ and let $u$ be much smaller, with $E(u)\le0$ and $\ip{g}{\nabla E(u)}\le0$. The path from $u$ to $u+g$ and on to $g$ lies in $\{E<0\}$ except possibly at its start (\lean{Landscape/\allowbreak{}Desc.lean}). In~(iv) take for $g$ small multiples of $\pm\psi$, with $\psi$ as in the proof of Lemma~\ref{lem:stab}. Then $\ip{\psi}{Bu}=-\lambda \zeta$, and the bound $\nm{u}\le C\abs{\zeta}$ makes the chart error smaller than this term. In~(iii), with $Q$ negative on the span of $g_1,g_2$, one descends along $\pm g_1$ according to the sign of $\ip{g_1}{\nabla E(u)}$ and joins both endpoints to a multiple of $g_2$. In all cases $\nu$ is first joined to its relaxation by the segment of Lemma~\ref{lem:red}(ii).
\end{proof}

\subsection{Orbits and sublevel sets}
The function $b\mapsto\nu((\tau_\mu)_b)$ has derivative $-\nm{\tau_\mu}^2$ at $b=0$ when $\nu=\mu$. By a sign change, every measure close to the orbit of $\mu$ has a shift on the slice close to $\mu$. Invariant statements therefore pass from the slice to a tube around the orbit. In particular critical orbits are isolated, and by compactness there are finitely many. A stable point is a strict local minimum in $\cQ$, and any other critical point lies in the closure of $\{F<F(\mu)\}$ (\lean{Landscape/\allowbreak{}Tube.lean}).

At a point of index one on a circle, the shift by $\ell_\mu$ maps $\varphi$ to $\pm\varphi$. If the sign is negative, shifting a point of the positive side along its orbit produces a point of the negative side, so $\alpha_+$ and $\alpha_-$ lie in the same component.

\begin{lemma}\label{lem:level}
Let $h\in\R$ and $F(\nu)\le h$. One of the following holds: all points of $\{F\le h\}$ near $\nu$ descend into a single path component of $\{F<h\}$; or $F(\nu)=h$ and $\nu$ is a strict local minimum; or $F(\nu)=h$ and $\nu$ is a critical point of index one whose two sides lie in different components and whose mode is fixed by the stabilizer. Moreover, path components of $\{F<h\}$ in $\cP(\T^d)$ are unions of orbits and project onto the path components in $\cQ$.
\end{lemma}

\begin{proof}
If $G(\Pi\nu)<h$, relax and move inside a ball of $\{G<h\}$. If $G(\Pi\nu)=h$ and $v=\nabla G(\Pi\nu)\ne0$, the upper bound of Lemma~\ref{lem:red}(iii) shows that the fixed offset $-v$ lowers $G$ below $h$ from every nearby $\theta$ with $G(\theta)\le h$. Otherwise $\nu$ is critical at level $h$ and Lemma~\ref{lem:local} applies. Since $\{F<h\}$ is locally path connected in this sense, orbits are connected and the quotient map is open, the preimage of a path in $\cQ$ cannot leave a component (\lean{Landscape/\allowbreak{}Level.lean}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:geo}]
On a small sphere $\{\dist(\cdot,m)=\rho\}$ one has $F>F(m)$, hence $F>b>F(m)$ by Lemma~\ref{lem:ld}, so $h\ge b$. A straight segment to another minimum shows $h<\infty$.

If another minimum $m'$ lay in $\overline{\cA}$, it could not have energy $h$, being a strict minimum, so it would lie in $\cA$. Relaxing a path from $m$ to $m'$ in $\{F<h\}$ gives a path along which $F\le G\circ\Pi\circ\gamma$, a continuous function with maximum below $h$, contradicting the definition of $h$. A minimizer of $F$ on $\overline{\cA}$ lies in $\cA$ and is a local minimum, hence equals $m$. Part~(c) and the description of gates follow from Lemma~\ref{lem:level}, and~(d) from Lemma~\ref{lem:local}(iv) and uniqueness of the mode up to sign.

If $\cS$ were empty, a continuous invariant function would separate $\overline{\cA}$ from the closure of $\{F<h\}\setminus\cA$ and the other minima. On an intermediate level set of this function $F>h$ by Lemma~\ref{lem:level}, so $F>b>h$ there, and every path to another minimum would exceed $b$ (\lean{Landscape/\allowbreak{}Geometry.lean}).
\end{proof}

\section{Local Gaussian integrals}\label{sec:gauss}

Let $(a,\varphi)$ be a stabilization of a critical point $\mu$. Let $b(\nu)$ be a phase of $\nu$ minimizing $\delta_b(\nu)$, and put $\zeta(\nu)=\zeta_{b(\nu)}(\nu)$. Write $Z_N(\mu)=e^{-NF(\mu)}\omega_N(\mu)$ and, for a function $u$ on configurations,
\[
I_N(u)=\frac1{Z_N(\mu)}\int_{\{\dist(\mu_x,\mu)<r\}}e^{-\frac a2N\zeta(\mu_x)^2}\,u(x)\,\Gamma(dx).
\]

\begin{proposition}\label{prop:gauss}
There are $R,c>0$ and $C$ with the following properties.
\begin{enumerate}
\item[(i)] If $\dist(\nu,\mu)<R$, then $b(\nu)$ is a phase, $\delta_{b(\nu)}(\nu)\le C\dist(\nu,\mu)$, and every phase $b'$ with $\delta_{b'}(\nu)<R$ satisfies $\mu_{b'}=\mu_{b(\nu)}$.
\item[(ii)] If $b'$ is a phase with $\delta_{b'}(\nu)<R$, then $F(\nu)\ge F(\mu)-\tfrac a2\zeta_{b'}(\nu)^2+c\,\delta_{b'}(\nu)^2$.
\item[(iii)] For $0<r\le R$, $I_N(1)\to1$, and for each integer $p$ the moments $I_N\bigl((1+N\dist(\mu_x,\mu)^2)^p\bigr)$ are bounded for large $N$.
\end{enumerate}
\end{proposition}

For an isolated minimum, (iii) is the classical Laplace asymptotics recalled in Section~\ref{sec:intro}. We prove the proposition in a fixed frame and then average over shifts.

\subsection{The form in a fixed frame}
Let $\kappa=\nm{k}^2$ and, for $\delta=\nu-\mu$,
\[
\mathcal{D}(\nu)=\ip{\delta}{W\delta}+a\,\delta(\varphi)^2+\kappa^{-1}\delta(k)^2,
\]
the last term being absent if $k=0$. On $L^2_0(\mu)$ this is the form of $a\,\varphi\otimes\varphi$ plus the compression of $K$ to $(\ker B)^\perp$, so the Fredholm determinant of the identity plus this operator is $\abs{\det B}$ by Lemma~\ref{lem:stab} (\lean{Framework/\allowbreak{}Ks.lean}, \lean{Qf.lean}). By~\eqref{eq:expand}, $e^{NF(\mu)}\,\Gamma=e^{-\frac N2\ip{\mu_x-\mu}{W(\mu_x-\mu)}}\,\mu^{\otimes N}$.

\begin{lemma}\label{lem:fixed}
\begin{enumerate}
\item[(i)] There is $c\in(0,1]$ such that for all $\varepsilon,\eta>0$ there are finitely many orthonormal smooth $e_i\in L^2_0(\mu)$ and numbers $\kappa_i\ge c-1$ for which $\mathcal{D}'(\nu)=\sum_i\kappa_i\delta(e_i)^2$ satisfies $\abs{\mathcal{D}-\mathcal{D}'}\le\varepsilon\ns{\delta}^2$ and $\abs{\prod_i(1+\kappa_i)^{-1/2}-\abs{\det B}^{-1/2}}\le\eta$.
\item[(ii)] There is $c'>0$ such that $\KL(\nu\,|\,\mu)+\tfrac12\mathcal{D}(\nu)\ge c'\ns{\delta}^2$ whenever $\nu(k)=0$ and $\ns{\delta}$ is small.
\item[(iii)] There are $r,\vartheta,\gamma>0$ and $C$ such that for large $N$ the function $e^{(1+\vartheta)(-\frac N2\mathcal{D}(\mu_x))_++\gamma N\ns{\mu_x-\mu}^2}$ on $\{\ns{\mu_x-\mu}<r\}$ is dominated by a function of $\mu^{\otimes N}$-integral at most $C$.
\item[(iv)] Let $\abs{\widetilde{\mathcal{D}}-\mathcal{D}}\le K\ns{\delta}^3$ on a set $\mathcal{W}$ of measures that contains a ball around $\mu$ and lies in a sufficiently small one, and whose trace on empirical measures is measurable. Then $\int_{\{\mu_x\in\mathcal{W}\}}e^{-\frac N2\widetilde{\mathcal{D}}(\mu_x)}\,d\mu^{\otimes N}\to\abs{\det B}^{-1/2}$, and the same integral with an extra factor $(1+N\ns{\mu_x-\mu}^2)^p$ stays bounded.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Truncate the Fourier expansion of $W$, keep the two rank-one terms, and diagonalize. The tail is small both against $\ns{\delta}^2$ and in trace norm. Determinants of coercive forms are stable under perturbations of small trace, by comparing finite sections in the eigenbases of both forms (\lean{Framework/\allowbreak{}Diag.lean}, \lean{Apx.lean}, \lean{Apx2.lean}).

(ii) Write $\Upsilon(f)=\log\mu(e^{f-\mu(f)})$, so that $\KL(\nu\,|\,\mu)\ge\delta(f)-\Upsilon(f)$. Hoeffding's bound $\Upsilon(f)\le\tfrac12\nm{f}_\infty^2$, applied to a weighted sum of Fourier modes, gives $\KL\ge k_0\ns{\delta}^2$. For $\nm{f}_\infty\le\beta\le1$ and $\mu(f)=0$ one has $\Upsilon(f)\le\tfrac{1+\beta}2\nm{f}^2$. With $f=\sum_i\delta(e_i)e_i$ and $Y=\sum_i\delta(e_i)^2$ this gives $\KL\ge\tfrac{1-\beta}2Y$ near $\mu$. Taking $\beta=c/8$, combining the two lower bounds with weights $1-\beta$ and $\beta$, and using $\mathcal{D}'\ge(c-1)Y$ proves the claim (\lean{Framework/\allowbreak{}Cum.lean}, \lean{Coer.lean}). Shifting back by the phase gives Proposition~\ref{prop:gauss}(ii).

(iii) Each coordinate fluctuation is subgaussian, and by convexity $\E_{\mu^{\otimes N}}e^{k_1N\ns{\mu_x-\mu}^2}$ is bounded uniformly in $\mu$ and $N$ (\lean{Analytic/\allowbreak{}Moments.lean}). For the finite-rank part keep only negative eigenvalues and put $z_i=\sqrt{m_iN/2}\,\delta(e_i)$ with $m_i=(1+c/2)(-\kappa_i)_+$. On a small ball $\abs{z_i}\le M$ with $M$ of order $r\sqrt N$. Rounding $z$ to the nearest point of $\Z^n$ gives the discrete Hubbard--Stratonovich majorant
\[
e^{\abs{z}^2}\le e^{n/4}\sum_{j\in\Z^n\cap[-M,M]^n}e^{-\abs{j}^2+2j\cdot z}.
\]
Each term is the exponential of a linear statistic whose tilt is $O(r)$. The sharp cumulant bound gives $\E e^{2j\cdot z}\le e^{(1-c'')\abs{j}^2}$, so the sum has bounded expectation. The tail of $\mathcal{D}$ and the extra weight are absorbed by convexity of the exponential (\lean{Framework/\allowbreak{}Grid.lean}, \lean{Bnd.lean}, \lean{Bnd2.lean}).

(iv) For $\mathcal{D}'$ the limit $\prod_i(1+\kappa_i)^{-1/2}$ follows from the central limit theorem and the uniform integrability provided by~(iii) (\lean{Analytic/\allowbreak{}CLT.lean}). To compare exponents $X,Y$ with $X\le Y+t\,gS$, where $S=N\ns{\delta}^2$ and $t\in[0,1]$, use $e^X\le e^Y+t\,e^{Y+gS}$. The cubic error is of this form when $\ns{\delta}$ is small, and elsewhere the extra exponential moment in~(iii) makes the contribution negligible for large $N$ (\lean{Framework/\allowbreak{}Lcmp.lean}, \lean{Lcmp2.lean}, \lean{Llim.lean}).
\end{proof}

\subsection{Circles}
\begin{lemma}\label{lem:avg}
Suppose $\mu$ lies on a circle. Near $\mu$ there is a unique small phase $\alpha(\nu)$, with $\abs{\alpha(\nu)}\le C\ns{\delta}$, and $\widetilde{\mathcal{D}}(\nu)=\ip{\delta}{W\delta}+a\,\zeta_{\alpha(\nu)}(\nu)^2+\kappa\,\alpha(\nu)^2$ differs from $\mathcal{D}(\nu)$ by $O(\ns{\delta}^3)$. For small $r$, a suitable $\theta\in(0,\ell_\mu/4]$ and continuous $v$,
\begin{multline*}
\Bigl(\int_{-\theta}^{\theta}e^{-\frac\kappa2Ns^2}\,ds\Bigr)\int e^{-\frac a2N\zeta^2}v(\dist(\mu_x,\mu))\one_{\{\dist<r\}}\,d\Gamma\\
=\ell_\mu\int_{\mathcal{W}}e^{-\frac a2N\zeta^2-\frac\kappa2N\alpha^2}v(\dist(\mu_x,\mu))\,d\Gamma,
\end{multline*}
where $\mathcal{W}$ is the set of $\nu$ in a small ball around $\mu$ with $\dist(\nu,\mu)<r$ and $\abs{\alpha(\nu)}<\theta$, and the integrals are over configurations.
\end{lemma}

\begin{proof}
Since $\partial_b\nu(g_b)=-\nu((g')_b)$ and $\mu(\tau_\mu')=\kappa$, the function $b\mapsto\nu((\tau_\mu)_b)$ decreases at a definite rate near $0$ for $\nu$ near $\mu$. This gives $\alpha$ and, by shifting, Proposition~\ref{prop:gauss}(i) (\lean{Framework/\allowbreak{}Ph1.lean}--\lean{Ph4.lean}). Expanding in the shift, $\nu(g)-\nu(g_s)=\mu(g')s+O((\ns{\delta}+\abs{s})\abs{s})$. As $\mu(\varphi')=\ip{\varphi}{k}=0$, we get $\zeta_\alpha=\delta(\varphi)+O(\ns{\delta}^2)$ and $\kappa\alpha=\delta(k)+O(\ns{\delta}^2)$.

Because $\varphi$ is fixed by the stabilizer, $\zeta$ is invariant under shifts. For fixed $x$ in the tube, integrating the window $e^{-\frac\kappa2N\alpha^2}\one_{\mathcal{W}}$ along the shifted configurations over one period gives the constant on the left. Integrating over $x$ and using invariance of $\Gamma$ gives the identity (\lean{Framework/\allowbreak{}Tube.lean}, \lean{Win.lean}, \lean{Orb.lean}, \lean{Avg.lean}).
\end{proof}

The integral of the window is $(1+o(1))\sqrt{2\pi/(\kappa N)}$. The set $\mathcal{W}$ satisfies the hypotheses of Lemma~\ref{lem:fixed}(iv). Combining the two lemmas, the integral over the tube, multiplied by $e^{NF(\mu)}$, is asymptotic to $\ell_\mu\sqrt{\kappa N/2\pi}\,\abs{\det B}^{-1/2}=\omega_N(\mu)$. The moment bounds transfer in the same way, since $\dist(\nu,\mu)\le\ns{\nu-\mu}$. For isolated points $\alpha=0$ and Lemma~\ref{lem:fixed} applies directly.

\section{The quasimode}\label{sec:quasi}

Fix a local minimum $m$ and write $\mathcal{C}_N=e^{-Nh}C_N$, so that $T_N=Z_N(m)/\mathcal{C}_N$.

\begin{proposition}\label{prop:quasi}
There are $r,c>0$ and, for all large $N$, invariant functions $f$ and $o$ with values in $[0,1]$ such that $f=1$ on $\{\dist(\mu_x,m)\le r\}$, $o=1$ on the target $\mathcal{T}$ of radius $r$, $f=0$ wherever $o>0$, and $\Gamma\{o<1\}\le e^{N(\Delta-c)}Z_N(m)$. Moreover
\[
\frac{\cE(f)}{\mathcal{C}_N}\to1,\qquad \frac{\nm{Lf}^2}{\mathcal{C}_N}\to0,\qquad \frac{\nm{f}^2}{Z_N(m)}\to1,\qquad \frac{\int f\,d\Gamma}{Z_N(m)}\to1.
\]
\end{proposition}

\subsection{Cutoffs on the space of measures}
\begin{lemma}\label{lem:cut}
Let $\mathcal{K}_1,\mathcal{K}_0\subset\cP(\T^d)$ be disjoint closed sets that are unions of classes. There is a continuous function $\Upsilon:\cP(\T^d)\to[0,1]$, constant on classes, equal to $1$ on $\mathcal{K}_1$ and to $0$ on $\mathcal{K}_0$, such that $\chi(x)=\Upsilon(\mu_x)$ is smooth and its first and second derivatives in each coordinate are $O(1/N)$. In particular $\abs{\nabla\chi}^2+\abs{L\chi}\le C$. Such cutoffs exist between the balls of radii $r_1<r_2$ around a critical point and around the set of other minima.
\end{lemma}

\begin{proof}
Finitely many Fourier coefficients separate the two compact sets. Take a smooth Urysohn function of these coefficients and, in setting~(II), average it over the rotations induced by shifts (\lean{Framework/\allowbreak{}Cutoff.lean}).
\end{proof}

\subsection{The coordinate across a gate}
\begin{lemma}\label{lem:coord}
Let $\mu$ represent a gate, with mode $\varphi$ of rate $\lambda$. For $\dist(\mu_x,\mu)<r$ small, the function $z(x)=\zeta(\mu_x)$ is smooth and invariant, $\abs{z(x)}\le C\dist(\mu_x,\mu)$, and
\[
\abs{N\abs{\nabla z}^2-1}\le C\dist(\mu_x,\mu),\qquad \abs{Lz-\lambda z}\le C\bigl(\dist(\mu_x,\mu)^2+N^{-1}\bigr).
\]
In setting~(II) every gate lies on a circle.
\end{lemma}

\begin{proof}
For smooth $g$, the generator applied to $x\mapsto\mu_x(g)$ is $\mathcal{L}_{\mu_x}g$, where $\mathcal{L}_\nu g=\nu(\Delta g-\nabla U_\nu\cdot\nabla g)$. With $\delta=\nu-\mu$ one has the exact expansion $\mathcal{L}_\nu g=-\delta(BAg)-\delta(\nabla(W\delta)\cdot\nabla g)$ (\lean{Framework/\allowbreak{}Lin.lean}). For an isolated gate, $z(x)=\mu_x(\varphi)$, $N\abs{\nabla z}^2=\mu_x(\abs{\nabla\varphi}^2)$ and $\mathcal{L}_\nu\varphi=\lambda\nu(\varphi)+O(\ns{\delta}^2)$.

On a circle we may shift so that the phase at $x$ is $0$. By the implicit function theorem the phase is locally a smooth function of the configuration. Differentiating the phase equation shows that $\nabla z$ coincides at $x$ with the gradient of $\mu_x(\varphi+\vartheta\tau_\mu)$, where $\vartheta=-\mu_x(\varphi')/\mu_x(\tau_\mu')=O(\ns{\delta})$, and that the second derivatives differ by $O(N^{-2})$ in each coordinate. The additional term $\vartheta\mathcal{L}_{\mu_x}\tau_\mu$ is quadratic in $\ns{\delta}$ (\lean{Framework/\allowbreak{}Frame.lean}, \lean{Est.lean}).

If an isolated critical point in setting~(II) had index one, it would be uniform. Every shift of $A\varphi$ would then have $Q<0$, and some shift would lie in the hyperplane on which $Q\ge0$.
\end{proof}

\subsection{The profile}
Choose the sign of $\varphi$ so that $\zeta>0$ on the side of the well. Let $\varpi$ be a fixed smooth function with values in $[0,1]$, equal to $1$ for $t^2\le\epsilon^2/2$ and to $0$ for $t^2\ge\epsilon^2$, and put
\[
\mathfrak{p}(t)=\frac1{\mathfrak{z}}\int_{-\epsilon}^t e^{-\frac\lambda2Ns^2}\varpi(s)\,ds,\qquad \mathfrak{z}=\int_\R e^{-\frac\lambda2Ns^2}\varpi(s)\,ds=(1+O(N^{-1}))\sqrt{\frac{2\pi}{\lambda N}}.
\]

\begin{lemma}\label{lem:core}
Let $M_x=1+N\dist(\mu_x,\mu)^2$. For large $N$ and $\dist(\mu_x,\mu)<r$,
\begin{gather*}
\Bigl|\abs{\nabla(\mathfrak{p}\circ z)}^2-\frac\lambda{2\pi}e^{-\lambda Nz^2}\Bigr|\le\frac{C}{\sqrt N}M_x^2\,\frac\lambda{2\pi}e^{-\lambda Nz^2},\\
\bigl(L(\mathfrak{p}\circ z)\bigr)^2\le\frac CN M_x^2\,\frac\lambda{2\pi}e^{-\lambda Nz^2}.
\end{gather*}
Consequently the integrals of $\abs{\nabla(\mathfrak{p}\circ z)}^2$ and $(L(\mathfrak{p}\circ z))^2$ against $\Gamma$ over $\{\dist(\mu_x,\mu)<r'\}$ are $(1+o(1))$ and $o(1)$ times $\frac\lambda{2\pi}Z_N(\mu)$, for $0<r'\le r$.
\end{lemma}

\begin{proof}
Write $G_x=N\abs{\nabla z}^2$. Then $\abs{\nabla(\mathfrak{p}\circ z)}^2=\mathfrak{z}^{-2}N^{-1}\varpi(z)^2G_x\,e^{-\lambda Nz^2}$, where $\mathfrak{z}^{-2}N^{-1}\to\lambda/2\pi$ and $1-\varpi(z)\le C z^2$. Moreover
\[
L(\mathfrak{p}\circ z)=\mathfrak{z}^{-1}e^{-\frac\lambda2Nz^2}\Bigl[\varpi(z)\bigl(Lz-\lambda z-\lambda z(G_x-1)\bigr)+N^{-1}\varpi'(z)G_x\Bigr].
\]
Lemma~\ref{lem:coord} and the bounds $\dist\le M_x/\sqrt N$, $\dist^2\le M_x/N$ give the pointwise estimates. The weight $e^{-\lambda Nz^2}$ is that of $I_N$ for the stabilization $(2\lambda,\varphi)$, so Proposition~\ref{prop:gauss}(iii) concludes.
\end{proof}

\subsection{Gluing}
\begin{lemma}\label{lem:glue}
For a small radius $r$ there are widths $\epsilon_s>0$ and cutoffs $\Upsilon,\Upsilon_o,\chi_s$ as in Lemma~\ref{lem:cut}, one $\chi_s$ for each gate $s$, with the following properties. Let $\varsigma$ be a smooth step equal to $0$ below $3/8$ and to $1$ above $5/8$, and
\[
f=f_0+\sum_{s\in\cS}\chi_s\,(\mathfrak{p}_s\circ z_s-f_0),\qquad f_0=\varsigma\circ\Upsilon,\qquad o=\varsigma\circ\Upsilon_o,
\]
evaluated at $\mu_x$. Then $f$ and $o$ satisfy Proposition~\ref{prop:quasi}.
\end{lemma}

\begin{proof}
Let the \emph{cores} be the balls $\{\dist(\cdot,s)<r/2\}$. The radius $r$ is chosen so that the closed balls of radius $r$ around $m$, the gates and the other minima are disjoint. The width satisfies $\epsilon_s<c_sr/2$, where $c_s$ is the constant of Proposition~\ref{prop:geo}(d) in terms of $\dist$, and $\lambda_s\epsilon_s^2<\Delta$. Call \emph{forbidden} the union of $\{F\le F(m)-\Delta/2\}$ and the target of radius $r$. Take $\Upsilon=1$ on $\overline{\cA}$ minus the cores and near $m$, and $\Upsilon=0$ on the closure of $\{F<h\}\setminus\cA$ minus the cores, at the other minima and on the forbidden set. These sets are disjoint because the two closures meet only at gates. Take $\Upsilon_o=1$ on the forbidden set and $\Upsilon_o=0$ on $\{\Upsilon\ge3/8\}$ and within $r$ of the gates, and let $\chi_s$ pass from $1$ to $0$ between distances $r/2$ and $3r/4$ from $s$.

Consider $\nu$ with $F(\nu)\le h$ outside the cores. By Proposition~\ref{prop:geo}(c), $\Upsilon(\nu)\in\{0,1\}$. If also $\dist(\nu,s)<r$, then $\abs{\zeta_s(\nu)}>\epsilon_s$ with the sign matching $\Upsilon(\nu)$. Hence $f$ is locally constant near every such $\nu$. Outside this open set and the cores, $F>h$, and there $\abs{\nabla f}^2$ and $(Lf)^2$ grow at most polynomially in $N$, so Lemma~\ref{lem:ld} makes their contribution negligible against $\mathcal{C}_N$. Summing Lemma~\ref{lem:core} over the gates gives the first two limits.

Outside $\{\dist(\cdot,m)<r/2\}$, $f$ can be positive only on a closed set where $F>F(m)$, by Proposition~\ref{prop:geo}(b) and because $F\ge h-\lambda_s\epsilon_s^2>F(m)$ where $\zeta_s\ge-\epsilon_s$. Proposition~\ref{prop:gauss}(iii) at $m$ gives the last two limits. Finally $F>F(m)-\Delta/2$ on the closed set $\{\Upsilon_o\le5/8\}$, and Lemma~\ref{lem:ld} yields the bound on $\Gamma\{o<1\}$ with $c=\Delta/4$ (\lean{Framework/\allowbreak{}Build.lean}, \lean{Lim.lean}, \lean{Quasi.lean}).
\end{proof}

\section{Spectral separation}\label{sec:sep}

\begin{proposition}\label{prop:sep}
For every $r>0$ there is $c>0$ such that the following holds for large $N$. For every invariant $u$,
\[
c\nm{u}^2\le\cE(u)+\int_{\cM_r}u^2\,d\Gamma,
\]
where $\cM_r$ is the set of configurations within distance $r$ of some local minimum. Moreover, for every local minimum $m$ there is a continuous $\varrho\ge0$ with $\int\varrho\,d\Gamma=1$ and $\int_{\{\dist(\mu_x,m)>r\}}\varrho\,d\Gamma\le e^{-cN}$ such that $c\nm{u}^2\le\cE(u)+\int_{\mathcal{T}}u^2\,d\Gamma$ whenever $\ip{\varrho}{u}=0$.
\end{proposition}

We say that a weight $e^{-H}$ on a torus has Poincar\'e constant $c$ if $c\int u^2e^{-H}\le\int\abs{\nabla u}^2e^{-H}$ for all $u$ of mean zero.

\subsection{Conditional Poincar\'e inequalities}
\begin{lemma}\label{lem:poin}
\begin{enumerate}
\item[(i)] If the Hamiltonian $H$ of $N$ particles is such that each one-particle conditional law has Poincar\'e constant $c_1$ and $\sum_{i\ne j}\xi_i\cdot\nabla_i\nabla_jH\,\xi_j\ge-\varepsilon\abs{\xi}^2$ with $\varepsilon<c_1$, then $e^{-H}$ has Poincar\'e constant $c_1-\varepsilon$.
\item[(ii)] Given $A_0,B_0$ and $\varepsilon<e^{-2(A_0+B_0)}$ there is $c>0$ such that, for every smooth symmetric kernel $W'$ with $\abs{W'}\le B_0$ and $N^{-1}\sum_{i,j}\xi_i\cdot\nabla_y\nabla_zW'(x_i,x_j)\,\xi_j\ge-\varepsilon\abs{\xi}^2$, for all large $N$ and every potential $V'$ with $\abs{V'}\le A_0$, the Gibbs measure of the Hamiltonian built from $V'$ and $W'$ has Poincar\'e constant $c$.
\end{enumerate}
\end{lemma}

\begin{proof}
The Poincar\'e inequality with constant $c$ is equivalent to $c\int\abs{\nabla g}^2e^{-H}\le\int(L_Hg)^2e^{-H}$, where $L_H=\Delta-\nabla H\cdot\nabla$, one direction using solvability of $-L_Hg=u$. By the Bochner identity, the right-hand side splits into the contributions $\int(L_{H,i}g)^2e^{-H}$ of single particles, nonnegative mixed second derivatives, and the off-diagonal Hessian form. Applying the criterion slice by slice gives~(i). For~(ii), the flat torus has constant $1$ and a potential of oscillation $K$ has constant $e^{-K}$. The diagonal terms $i=j$ of the form contribute $O(1/N)$. This is the argument of~\cite{GLWZ22,Wan24,Mon24}.
\end{proof}

\subsection{The auxiliary field}
Take features $\Phi$ as in Lemma~\ref{lem:red} and couple $x$ to $\theta\in\R^J$ through the joint energy $H_N(x)+\frac N2\abs{\theta-\Pi\mu_x}^2$. Let $\mathcal{Z}(\theta)=\int e^{-\frac N2\abs{\theta-\Pi\mu_x}^2}\,\Gamma(dx)$, let $\nu_\theta$ be the conditional law of $x$, and put $\bar u(\theta)=\nu_\theta(u)$. For a compactly supported continuous weight $\psi$ on $\R^J$,
\[
\int\psi\,\nu_\theta(u)\,\mathcal{Z}\,d\theta=\int u(x)\Bigl(\int\psi(\theta)e^{-\frac N2\abs{\theta-\Pi\mu_x}^2}\,d\theta\Bigr)\Gamma(dx).
\]
A \emph{window} is a pair of such weights $\psi,\psi'\ge0$ with $\psi\le1$ such that for small steps $s$ from a point where $\psi\ne0$ one has $\psi'(\theta+s)\ge1$, and $\psi(\theta+s)\ge\psi(\theta)$ if $G(\theta+s)\le G(\theta)$.

\begin{lemma}\label{lem:field}
The features $\Phi$ and a window $(\psi_0,\psi_0')$ cut out by levels of $G$ can be chosen so that $C^{-1}e^{-NG}\le\mathcal{Z}\le Ce^{-NG}$, $\nu_\theta\bigl(e^{cN\ns{\mu_x-\rho_\theta}^2}\bigr)\le C$, and for large $N$: the inner integral above with $\psi=\psi_0$ is at least half of $(2\pi/N)^{J/2}$ for every $x$; wherever $\psi_0'\ne0$ the law $\nu_\theta$ has Poincar\'e constant $c$; and there $\abs{\nabla\bar u}^2\le CN\,\nu_\theta(\abs{\nabla u}^2)$.
\end{lemma}

\begin{proof}
The law $\nu_\theta$ is the Gibbs measure for the potential $V-\theta\cdot\Phi$ and the kernel $W_r$, and $\rho_\theta$ is a critical point of its free energy. Hence, with $\delta=\mu_x-\rho_\theta$,
\[
\mathcal{Z}(\theta)\,\nu_\theta(g)=e^{-NG(\theta)}\,\E_{\rho_\theta^{\otimes N}}\bigl[e^{-\frac N2\ip{\delta}{W_r\delta}}g\bigr].
\]
If $\ip{\delta}{W_r\delta}\ge-\varepsilon\ns{\delta}^2$ with $\varepsilon$ small, the upper bound and the moment bound follow from the exponential moment of $N\ns{\delta}^2$. The lower bound follows by restricting to $\{N\ns{\delta}^2\le C\}$. Since $\abs{\Pi\nu}$ is bounded independently of the chosen frequencies, so are the level of $G$ needed to capture the kernel around every $\Pi\mu_x$ and the potential $V-\theta\cdot\Phi$ below that level. One then chooses enough frequencies for Lemma~\ref{lem:poin}(ii) to apply. Finally $\nabla\bar u=N\,\mathrm{Cov}_{\nu_\theta}(u,\Pi\mu_x)$, the covariance is bounded through the Poincar\'e inequality, and $\abs{\nabla_x\mu_x(\Phi_j)}^2=O(1/N)$ (\lean{Analytic/\allowbreak{}Disint.lean}, \lean{Conc.lean}, \lean{Setup.lean}).
\end{proof}

\subsection{One-step descent}
Write $\langle g\rangle_\psi=\int\psi\,g\,e^{-NG}\,d\theta$. Besides the upper bound of Lemma~\ref{lem:red}(iii), $G$ satisfies $G(\theta+v)\ge G(\theta)+\nabla G(\theta)\cdot v-C\abs{v}^2$. We say that $G$ \emph{descends} on a family of sets $D_t$ if there are a finite set of vectors $w$ with $\abs{w}\le1$ and $\gamma>0$ such that for small $t>0$ and $\theta\in D_t$ some $w$ satisfies $G(\theta+tw)\le G(\theta)-\gamma t^2$.

\begin{lemma}\label{lem:desc}
\begin{enumerate}
\item[(i)] Let $(\psi,\psi')$ be a window and suppose $G$ descends on $(D_t)$. There are $K$ and $\ell>0$ such that for large $N$, every compactly supported continuous $\eta\ge0$ with $\psi\le\eta$ on $\{\psi\ne0\}\setminus D_{\ell/\sqrt N}$, and every smooth $v$,
\[
\langle v^2\rangle_\psi\le2\langle v^2\rangle_\eta+\frac KN\langle\abs{\nabla v}^2\rangle_{\psi'}.
\]
\item[(ii)] $G$ descends on $D_t=\{\abs{\nabla G}^2\ge4(J+1)t^2\}$.
\item[(iii)] For every $b$ and every open set $O$ containing $\Pi\mu$ for all stable $\mu$, $G$ descends on $\{G\le b\}\setminus O$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Fix $s=tw$ and a weight $p\le\psi$ supported where $N(G(\theta)-G(\theta+s))\ge M$. From $v(\theta)^2\le2v(\theta+s)^2+2\abs{s}^2\int_0^1\abs{\nabla v(\theta+ts)}^2dt$ and a change of variables,
\[
\langle v^2\rangle_p\le2e^{-M}\langle v^2\rangle_\psi+2e^{M'}\abs{s}^2\langle\abs{\nabla v}^2\rangle_{\psi'},
\]
where $M'=O(N\abs{s}^2)$ bounds the increase of $NG$ along the segment. Choose $p=p_w$ for each direction so that the $p_w$ together with $\eta$ cover $\psi$, take $M=4n_0+1$ with $n_0$ the number of directions and $\gamma\ell^2=2M$, sum, and absorb.

(ii) Use the coordinate directions and the upper bound on $G$.

(iii) Near $\Pi\mu$ for an unstable $\mu$, pick a small $g$ in the chart with $Q(g)<0$ and put $w=\Pi((1+g)\mu)-\Pi\mu$. If $\rho_\theta=(1+u)\mu$, evaluating $F_{\theta\pm tw}$ at $(1+u\pm tg)\mu$ leaves the penalty unchanged, so $G(\theta+tw)+G(\theta-tw)\le2G(\theta)-2\gamma t^2$ by the chart estimate. Finitely many such neighborhoods cover the unstable critical points, and elsewhere on the compact set $\{G\le b\}\setminus O$ the gradient is bounded below (\lean{Analytic/\allowbreak{}Geo.lean}, \lean{Wells.lean}).
\end{proof}

\subsection{Inside a well}
\begin{lemma}\label{lem:inwell}
Let $m$ be a local minimum and $r>0$. There are an invariant window $(\psi,\psi')$ with $\psi(\Pi m)=1$ and $\psi'\le1$, supported where $\dist(\rho_\theta,m)<r$ and $G<F(m)+2$, and $K$ such that for large $N$ and every smooth invariant $v$ there is $a$ with $\langle(v-a)^2\rangle_\psi\le\frac KN\langle\abs{\nabla v}^2\rangle_{\psi'}$.
\end{lemma}

Here invariance refers to the action of shifts on features by rotations.

\begin{proof}
If $\rho_\theta=(1+u)\mu$ is near $\mu=m$ and on the slice, then $\ip{u}{\nabla E(u)}=\nabla G(\theta)\cdot(\Pi\rho_\theta-\Pi\mu)$. Coercivity of $Q$ gives $c\nm{u}^2\le\abs{\nabla G}\,\abs{\Pi\rho_\theta-\Pi\mu}$, and since $\theta-\Pi\mu=\nabla G+(\Pi\rho_\theta-\Pi\mu)$ we obtain that the distance from $\theta$ to the orbit of $\Pi m$ is at most $C\abs{\nabla G(\theta)}$. The window is cut out by a level slightly above $F(m)$ inside a tube around $m$. By Lemma~\ref{lem:desc}(ii), $G$ descends on the window outside a tube of radius of order $t$ around the orbit.

On a ball of radius $R_0$ one has the unweighted inequality $\inf_a\int(v-a)^2\le KR_0^2\int\abs{\nabla v}^2$, the second integral over a doubled ball, by averaging $(v(\theta+s)-v(\theta))^2$ over $s$ (\lean{Analytic/\allowbreak{}Shift.lean}). For invariant $v$, integrals against a bump equal integrals against its average over the action. Normalizing this average gives a weight that is at least $1$ near the orbit. The normalization for the doubled bump is comparable because the sublevel sets of $b\mapsto\abs{\Pi m_b-\Pi m}^2$, a trigonometric polynomial, are doubling; when $m$ lies on a circle its zeros are finitely many and quadratic. Within distance $O(N^{-1/2})$ of the orbit the weight $e^{-NG}$ varies by a bounded factor. Applying Lemma~\ref{lem:desc}(i) to $v-a$ concludes.
\end{proof}

\subsection{Transfer to configurations}
\begin{lemma}\label{lem:transfer}
Let $\mathcal{X}$ be a finite set of local minima and let $\psi,\psi'$ be nonnegative compactly supported continuous weights, with $\psi$ equal to $1$ at $\Pi m$ for every minimum $m$ outside $\mathcal{X}$ and with $\psi'\le\psi_0'$. Suppose $\langle v^2\rangle_\psi\le\frac KN\langle\abs{\nabla v}^2\rangle_{\psi'}$ for smooth invariant $v$ satisfying a condition $P$. Then for large $N$, every invariant $u$ such that $\bar u$ satisfies $P$ obeys $c\nm{u}^2\le\cE(u)+\int u^2\one_{\{\dist(\mu_x,\mathcal{X})\le r\}}\,d\Gamma$.
\end{lemma}

\begin{proof}
In the space of the field, apply Lemma~\ref{lem:desc} on $\psi_0$ with a core weight covering the $\theta$ for which $\rho_\theta$ is near $\mathcal{X}$, together with $\psi$, and bound the part on $\psi$ by the hypothesis. On configurations, $\frac12(2\pi/N)^{J/2}\nm{u}^2\le\int\psi_0\,\nu_\theta(u^2)\,\mathcal{Z}\,d\theta$. Split $\nu_\theta(u^2)=\Var_{\nu_\theta}(u)+\bar u^2$. The variances cost $C\cE(u)$, and the gradient term in the field costs $C\cE(u)$ by Lemma~\ref{lem:field}. Where the core weight is positive, $\nu_\theta$ puts mass at most $\varepsilon$ outside a cutoff $\chi$ supported within $r$ of $\mathcal{X}$, so $\bar u^2\le2\nu_\theta(\chi u^2)+2\varepsilon\,\nu_\theta(u^2)$. The term in $\varepsilon$ is absorbed.
\end{proof}

Taking for $\mathcal{X}$ all minima gives the first part of Proposition~\ref{prop:sep}. For the second, let $\varrho(x)$ be proportional to $\int\psi(\theta)e^{-\frac N2\abs{\theta-\Pi\mu_x}^2}\,d\theta$. Then $\ip{\varrho}{u}=0$ means $\int\psi\,\bar u\,\mathcal{Z}\,d\theta=0$, so that $\langle\bar u^2\rangle_\psi\le C^2\langle(\bar u-a)^2\rangle_\psi$ for every $a$. The mass of $\varrho$ far from $m$ is controlled by the concentration of $\nu_\theta$.

\section{Confinement}\label{sec:lyap}

\begin{proposition}\label{prop:lyap}
Let $m$ be a local minimum and $R>0$. There are $r,c>0$ and $C$ such that for large $N$ there is a function $\Xi$ with values in $[0,1]$ satisfying $\Xi=1$ on $\{\dist(\mu_x,m)\ge R\}$, $\Xi\le e^{-cN}$ on $\{\dist(\mu_x,m)\le r\}$ and $L\Xi\le Ce^{-cN}$ everywhere.
\end{proposition}

In this section we work with densities relative to $dy$ and their Fourier coefficients, with the flat inner product $\ip{\cdot}{\cdot}$ and norm $\nm{\cdot}$. Let $\mu=m$, $\mathfrak{H}g=g/\mu+Wg$, $\mathfrak{A}v=-\nabla\cdot(\mu\nabla v)$, and $\mathfrak{t}=\mu'$ if $\mu$ lies on a circle and $\mathfrak{t}=0$ otherwise. The expansion of Section~\ref{sec:quasi} reads $\mathcal{L}_{\mu+\delta}v=-\ip{\delta}{\mathfrak{H}\mathfrak{A}v}-\delta(\nabla(W\delta)\cdot\nabla v)$.

\subsection{A smoothed quadratic form}
For $\Lambda\ge1$ let $\mathcal{S}_\Lambda$ be the Fourier multiplier $(1+\abs{n}^2/\Lambda)^{-(d+4)}$. For $\delta$ of mass zero put $g=\mathcal{S}_\Lambda\delta$ and
\[
w=\mathfrak{H}g+\ip{\mathfrak{t}}{g}\,\mathfrak{t},\qquad \Psi(g)=\ip{g}{w},\qquad \mathfrak{s}(g)=\ip{\mathcal{S}_\Lambda\mathfrak{t}+g'}{w}.
\]
Up to sign, $\mathfrak{s}$ is half the derivative of $\Psi(\mathcal{S}_\Lambda(\nu_b-\mu))$ with respect to $b$.

\begin{lemma}\label{lem:lyapcore}
The form $\Psi$ is comparable to $\nm{g}^2$ on smooth $g$ of mass zero. There are $\Lambda\ge1$ and $c,r>0$, $C\ge0$ such that for such $g$ with $\nm{g}^2\le r$ and $\ns{\delta}\le r$, where $\delta=\mathcal{S}_\Lambda^{-1}g$,
\[
\mathcal{L}_{\mu+\delta}(\mathcal{S}_\Lambda w)\le-c\,\Psi(g)+C\varepsilon^2
\]
whenever $\mathfrak{t}=0$ or $\abs{\mathfrak{s}(g)}\le\varepsilon$.
\end{lemma}

\begin{proof}
Coercivity of $\ip{g}{\mathfrak{H}g}$ on hyperplanes transverse to $\mathfrak{t}$ follows by compactness: along a minimizing sequence $Wg_j$ has a convergent subsequence, and the limit yields a kernel element (\lean{Stochastic/\allowbreak{}Coercive.lean}).

The ratio of the multiplier at $n$ and $n'$ differs from $1$ by $O\bigl(\Lambda^{-1/2}(1+\abs{n-n'}^2)^{d+5}\bigr)$. Hence conjugating multiplication by a smooth function with $\mathcal{S}_\Lambda$ produces an error of relative size $O(\Lambda^{-1/2})$. The linear dissipation $\ip{\delta}{\mathfrak{H}\mathfrak{A}\mathcal{S}_\Lambda w}$ equals $\int\nabla(\mathcal{S}_\Lambda\mathfrak{H}\mathcal{S}_\Lambda^{-1}g)\cdot(\mathcal{S}_\Lambda^{-1}\mu\mathcal{S}_\Lambda)\nabla w\,dy$. For every $\varepsilon'>0$ and large $\Lambda$ it is at least $c_1\nm{\nabla w}^2-C_1\nm{\nabla(w-\mathfrak{H}g)}^2-\varepsilon'\nm{g}^2$ (\lean{Stochastic/\allowbreak{}Weight.lean}, \lean{Dissip.lean}).

Since $\mathfrak{t}$ lies in the kernel of $\mathfrak{H}$, $\ip{\mathfrak{t}}{w}=\ip{\mathfrak{t}}{g}\nm{\mathfrak{t}}^2$. Thus smallness of $\mathfrak{s}$ bounds $\nm{\nabla(w-\mathfrak{H}g)}^2$ by $C(\varepsilon^2+(\Lambda^{-1}+\nm{g}^2)\nm{\nabla w}^2)$. The nonlinear term is at most $r\,C(\nm{g}^2+\nm{\nabla w}^2)$, because $\nabla(W\delta)$ has size $O(\ns{\delta})$ in every Sobolev norm and multiplication by it remains bounded after conjugation by $\mathcal{S}_\Lambda$. As $\Psi(g)\le C\nm{\nabla w}^2$, choosing $\Lambda$ large and $r$ small concludes.
\end{proof}

\subsection{Truncation and phases}
Let $\Psi_J(\delta)=\Psi(\mathcal{S}_\Lambda\delta_J)$, where $\delta_J$ keeps the frequencies in $[-J,J]^d$, and let $v_J$ be the truncation of $\mathcal{S}_\Lambda w$, so that $2v_J$ is the gradient of $\Psi_J$.

\begin{lemma}\label{lem:trunc}
Given $R>0$ there are $J$, $\vartheta,c,\varepsilon,\eta>0$ and finitely many shifts $b_j$ with the following properties for every $\nu\in\cP(\T^d)$. Put $\delta_j=\nu_{b_j}-\mu$. One has $\Psi_J(\delta)\le C\ns{\delta}^2$, and $\Psi_J(\delta)\le\vartheta$ implies $\ns{\delta}<R$. Some $j$ satisfies $\Psi_J(\delta_j)\le C\dist(\nu,\mu)^2+\vartheta/16$. If $\Psi_J(\delta_j)\le\vartheta$ and $\Psi_J(\delta_j)\le\min_i\Psi_J(\delta_i)+\eta$, then $\mathcal{L}_{\nu_{b_j}}v_J\le-c\,\Psi_J(\delta_j)+c\vartheta/8$.
\end{lemma}

\begin{proof}
The coefficients of $\delta$ are bounded by $2$, so the smoothing makes all truncation errors small uniformly in $\delta$ as $J\to\infty$, and $\ns{\delta}^2\le C\nm{\mathcal{S}_\Lambda\delta_J}^2$ up to a small tail. On a circle take a fine uniform grid of shifts. A near-minimizer of a function with second derivative bounded by $M$ has small first derivative, since $(f')^2\le4M(f-\inf f)$. This controls $\mathfrak{s}$ at every near-minimizing grid point. Otherwise the single shift $0$ suffices.
\end{proof}

\subsection{The confinement function}
\begin{lemma}\label{lem:conf}
Let $Y_j(x)=\Psi_J(\delta_j)$ for $\nu=\mu_x$, $\gamma=\beta N$ with $\beta>0$ suitably small, $Y=\gamma^{-1}\log\bigl(n_0/\sum_{j\le n_0}e^{-\gamma Y_j}\bigr)$ and $\Xi=\mathfrak{e}(\gamma(Y-7\vartheta/8))$, where $\mathfrak{e}'(s)$ is proportional to $e^s$ times a smooth cutoff that vanishes for $s\ge0$, and $\mathfrak{e}(0)=1$. Then $\Xi$ has the properties of Proposition~\ref{prop:lyap}.
\end{lemma}

\begin{proof}
Write $\mathcal{N}(u)=Lu+\gamma\abs{\nabla u}^2$. One has $LY_j\le2\mathcal{L}v_J+C/N$ and $N\abs{\nabla Y_j}^2\le CY_j$ (\lean{Stochastic/\allowbreak{}Real.lean}), so for small $\beta$ and large $N$, $\mathcal{N}(Y_j)\le-cY_j+3c\vartheta/8$ at the near-minimizers of Lemma~\ref{lem:trunc}. A direct computation gives $\mathcal{N}(Y)\le\sum_jp_j\mathcal{N}(Y_j)$ with $p_j\propto e^{-\gamma Y_j}$, and the terms with $Y_j>\min_iY_i+\eta$ have exponentially small weight. Since $\mathfrak{e}''\le\mathfrak{e}'$, we get $L\Xi\le\gamma\,\mathfrak{e}'(\gamma(Y-7\vartheta/8))\,\mathcal{N}(Y)$. This is nonpositive if $\min_jY_j\ge\vartheta/2$ and exponentially small otherwise. The values near and far from $m$ follow from Lemma~\ref{lem:trunc} and $\min_jY_j\le Y\le\min_jY_j+\gamma^{-1}\log n_0$.
\end{proof}

\section{From the quasimode to the law}\label{sec:law}

\subsection{Abstract resolvent estimates}
Let $\mathfrak{L}$ be a symmetric nonnegative operator on a real inner product space, with resolvents $(\beta+\mathfrak{L})^{-1}$ for $\beta>0$, and write $\nm{v}_{\mathfrak{L}}^2=\ip{\mathfrak{L}v}{v}$. Suppose $\nm{f}=1$, $\nm{f}_{\mathfrak{L}}^2=\rho^2$, $\nm{\mathfrak{L}f}\le\theta\rho$ with $0<\rho,\theta\le1/10$, and $\nm{v}\le\nm{v}_{\mathfrak{L}}$ for $v\perp f$. Put $\mathfrak{Q}=\frac12(\frac12+\mathfrak{L})^{-1}$ and $w^\perp=w-\ip{w}{f}f$.

\begin{lemma}\label{lem:mix}
\begin{enumerate}
\item[(i)] The gap on $f^\perp$ follows, for any $f$ with $\nm{f}=1$, if $\nm{\mathfrak{L}f}\le1$ and $3\nm{v}^2\le\nm{v}_{\mathfrak{L}}^2$ on the kernel of a linear functional that does not vanish at $f$.
\item[(ii)] Let $(\beta+\mathfrak{L})w=g$ with $\beta\ge0$, $D=\beta+\rho^2$, $k=\ip{g}{f}$, and $\ip{g}{p}\le\varkappa\nm{p}_{\mathfrak{L}}$ for some $\varkappa\ge0$ and all $p\perp f$. Then $\abs{D\ip{w}{f}-k}\le2\theta(\rho\varkappa+\abs{k})$ and $\rho\nm{w^\perp}\le2(\rho\varkappa+\abs{k})$.
\item[(iii)] Let $\mathrm{ev}$ be a linear functional with $\abs{\mathrm{ev}(z)}\le K\nm{z}$, $K2^{-n}\le\theta\rho$, $\abs{\mathrm{ev}(\mathfrak{Q}^if)}\le1$ for all $i$ and $\mathrm{ev}(\mathfrak{Q}^nf)\ge1-\theta$. If also $D\le1$, then $\abs{D\,\mathrm{ev}(\mathfrak{Q}^nw)-k}\le10\theta(\rho\varkappa+\abs{k})$.
\item[(iv)] Keep $\mathrm{ev}$ as in~(iii). Let $\mathfrak{L}_0,\mathfrak{L}_1$ be symmetric and nonnegative, $\nm{u}\le\nm{u}_{\mathfrak{L}_1}$, $\mathfrak{L}_0f=\mathfrak{L}f$, and let the form of $\mathfrak{L}_0$ lie below those of $\mathfrak{L}$ and $\mathfrak{L}_1$. If $0\le\beta\le\theta\rho$, $D\le1$, $(\beta+\mathfrak{L}_1)v=-(\beta+\mathfrak{L})f$ and $(\beta+\mathfrak{L})(\xi-v)=-(\beta+\mathfrak{L}_0)v$, then $\abs{\mathrm{ev}(\mathfrak{Q}^n\xi)}\le10\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Decompose $v=af+w$ with $w$ in the kernel. Orthogonality gives $\abs{a}\le\nm{w}$, and the cross term costs at most $2\nm{w}^2$.

(ii) Test the equation against $f$ and against $w^\perp$: $D\ip{w}{f}+\ip{\mathfrak{L}f}{w^\perp}=k$ and $\nm{w^\perp}_{\mathfrak{L}}^2\le\varkappa\nm{w^\perp}_{\mathfrak{L}}+\abs{\ip{w}{f}}\,\theta\rho\nm{w^\perp}$. Combining these gives $D\abs{\ip{w}{f}}\le2(\rho\varkappa+\abs{k})$ and then both claims.

(iii) For $p\perp f$, one step halves the orthogonal component and creates an amplitude along $f$ of at most $\theta\rho\nm{p}$. By induction $\abs{\mathrm{ev}(\mathfrak{Q}^np)}\le(2\theta\rho+K2^{-n})\nm{p}$.

(iv) By coercivity $\nm{v}$ and $\nm{v}_{\mathfrak{L}_0}$ are at most $2\theta\rho$. Apply~(iii) to $\xi-v$, taking $\varkappa=4\theta\rho$ and using $\abs{k}\le4(\theta\rho)^2$, and bound the contribution of $v$ by $2\nm{v}$.
\end{proof}

\subsection{Data at fixed $N$}
Let $r_f$, $c_q$, $f$, $o$ come from Proposition~\ref{prop:quasi}, and apply Proposition~\ref{prop:lyap} with $R=r_f$ to obtain $r_\Xi$ and $\Xi$. Take $r_0=\min(r_f,r_\Xi)$ in Theorem~\ref{thm:main} and fix $r<r_0$. Let $\mathcal{B}=\{\dist(\mu_x,m)\le r\}$. By Lemma~\ref{lem:cut} choose cutoffs $q_B$ and $q_T$ around $m$ and the other minima, equal to $1$ up to $r/2$ and to $0$ from $r$ on, and a cutoff $\chi$ equal to $1$ on $\mathcal{T}$ and to $0$ at distance at least $r_f$ from the other minima, so that $o=1$ where $\chi>0$. Put $q_D=\kappa o$ with $\kappa\ge1$ large enough that $-L\chi\le\theta_b\kappa$, for a small parameter $\theta_b$.

Let $3c$ be the constant of Proposition~\ref{prop:sep} at radius $r/2$. Then $-L+q_B+q_T\ge3c$, and $-L+q_D\ge3c$ on the kernel of $u\mapsto\ip{\varrho}{u}$, which does not contain $f$ for large $N$. We apply Lemma~\ref{lem:mix} on the space of invariant functions with inner product divided by $\nm{f}^2$ and operators divided by $c$, taking $\mathfrak{L}=(-L+q_D)/c$. With $\eta=\cE(f)/\nm{f}^2$ this gives $\rho^2=\eta/c$. For any fixed accuracy $\theta>0$ and large $N$, Proposition~\ref{prop:quasi} ensures $\abs{\eta T_N-1}\le\theta$, $\nm{Lf}^2\le\theta^2c\,\cE(f)$, $\abs{\int f\,d\Gamma-\nm{f}^2}\le\theta\nm{f}^2$ and $\eta\nm{1-o}^2\le c\nm{f}^2$. The last bound uses that $e^{N(\Delta-c_q)}Z_N(m)$ is exponentially smaller than $T_NZ_N(m)$.

For a rate $q\ge0$ let $\mathfrak{P}$ be the composition of $n$ steps $\frac c2\cR_q^{c/2}$ followed by the smoothing chain of Lemma~\ref{lem:smooth} with the same rate, and let $t_*$ be the sum of the inverse rates of all its steps. Evaluation at $x$ after smoothing is the functional $\mathrm{ev}$. The number $n$ is chosen polynomial in $N$, large enough to beat the smoothing constant and the exponential factors $T_N$ and $\Gamma((\T^d)^N)$. Since $T_N$ grows exponentially, $t_*/T_N\to0$ (\lean{Analytic/\allowbreak{}Scales.lean}, \lean{Glue.lean}, \lean{Assembly.lean}). The operator $\mathfrak{P}$ preserves order, and by comparison $(-L+q)z\le a$ with $a\ge0$ implies $z\le\mathfrak{P}z+at_*$. As $1-\Xi\le f$ and $q_D=0$ where $\Xi<1$, comparison with $1-\Xi$ minus an accumulated error gives, for $q=q_D$ and the constants $c',C$ of Proposition~\ref{prop:lyap}, $\mathfrak{P}f\ge1-\Xi-Ce^{-c'N}t_*\ge1-\theta$ on $\mathcal{B}$.

\subsection{Two-sided bounds}
\begin{lemma}\label{lem:bounds}
Fix $0<b_0\le b_1$ and $0<\theta\le10^{-3}$, and let $\theta_b=\theta b_0/(b_1+1)$. For large $N$ and $x\in\mathcal{B}$,
\[
(\beta+T_N^{-1})\,\cR_{q_T}^\beta1(x)\le1+100\theta\quad\text{for }0<\beta\le b_1/T_N,
\]
\[
(\beta+T_N^{-1})\,\Lambda_\beta(x)\ge1-100\theta\quad\text{for }b_0/T_N\le\beta\le b_1/T_N.
\]
\end{lemma}

\begin{proof}
\emph{Lower bound.} Let $w=\cR_{q_D}^\beta f$. Comparing with $\beta^{-1}(1-(1-\theta_b)\chi)$ shows $w\le\theta_b/\beta$ on $\mathcal{T}$. Since $(\beta-L)w=f-q_Dw\le1$, Lemma~\ref{lem:comp}(ii) gives $w-\theta_b/\beta\le\Lambda_\beta$. Here and below $\mathfrak{P}$ uses the rate $q_D$. Moreover $\mathfrak{P}w\le w+t_*$, since $(-L+q_D)(-w)\le1$, and Lemma~\ref{lem:mix}(iii) with $\varkappa=0$ evaluates $\mathfrak{P}w$ on $\mathcal{B}$.

\emph{Upper bound.} Let $u=\cR_{q_T}^\beta1$, $\sigma=\cR_{q_B+q_T}^\beta1$, $\pi=\cR_{q_B+q_T}^\beta q_B$, $w=\cR_{q_D}^\beta(1-o)$ and $\xi=\cR_{q_D}^\beta(q_D\pi)$. Heuristically, $\pi$ is the discounted probability of being killed near $m$ before reaching the target, and $\xi$ evaluates it at the point where the process is killed by $q_D$. With the chain for $q_B+q_T$, coercivity gives $\sigma\le t_*+1=:\bar\sigma$.

Suppose $u\le U$ on $\mathcal{B}$. Since $(\beta-L+q_B+q_T)u=1+q_Bu\le1+Uq_B$, comparison yields $u\le\bar\sigma+U\pi$ everywhere. Then $(\beta-L+q_D)(u-\bar\sigma-1-U\xi)\le1-q_Tu+q_D(u-\bar\sigma-U\pi)-q_D\le1-o$, so $u\le w+\bar\sigma+1+U\xi$. Applying the chain to $u-\bar\sigma-1-U\xi$ and using $\xi\le\mathfrak{P}\xi+1-\mathfrak{P}1$, we get $u\le\mathfrak{P}w+2t_*+2+U\bigl(\mathfrak{P}\xi+1-\mathfrak{P}f+\beta t_*\bigr)$ on $\mathcal{B}$.

Lemma~\ref{lem:mix}(iii) bounds $(\beta+\eta)\mathfrak{P}w$ by $1+35\theta$; here the admissibility bound on $\Gamma\{o<1\}$ controls $\varkappa$. For the return term, $v=\pi-f$ solves $(\beta-L+q_B+q_T)v=-(\beta-L)f$ and $(\beta-L+q_D)(\xi-v)=-(\beta-L)v$, so Lemma~\ref{lem:mix}(iv) with $\mathfrak{L}_0=-L/c$ gives $\mathfrak{P}\xi\le10\theta$. Thus every bound $U\ge0$ on $\mathcal{B}$ improves to $A_0+12\theta U$ with $A_0=(1+35\theta)/(\beta+\eta)+2t_*+2$. Iterating from $U=\beta^{-1}$ gives $(1-12\theta)u\le A_0$.
\end{proof}

\subsection{Conclusion}
\begin{lemma}\label{lem:taub}
For every $\varepsilon>0$ there are a finite set of numbers $b>0$ and $\delta>0$ with the following property. If $s:[0,\infty)\to[0,1]$ is nonincreasing, $T>0$, $\int_0^\infty e^{-bt/T}s(t)\,dt\ge\bigl((1+b)^{-1}-\delta\bigr)T$ and $\int_0^{t'}e^{-bt/T}s(t)\,dt\le\bigl((1+b)^{-1}+\delta\bigr)T$ for all such $b$ and $t'\ge0$, and $\int_0^{t'}s\le(1+\varepsilon)T$ for all $t'\ge0$, then $(1-\varepsilon)T\le\int_0^\infty s$ and $\sup_{t\ge0}\abs{s(tT)-e^{-t}}\le\varepsilon$.
\end{lemma}

\begin{proof}
Normalize $T=1$. The lower bound on the mean comes from $b=\varepsilon/2$. For the uniform bound take $b=1,\dots,n$. Closeness of the Laplace transforms at these points controls $\int_0^\infty e^{-t}P(e^{-t})(s(t)-e^{-t})\,dt$ for polynomials $P$, hence, by the Weierstrass approximation theorem, for continuous test functions. Testing against tent functions supported on short windows $[a,a+a']$ and using monotonicity gives $s(a+a')\le e^{-a}+\varepsilon/2$ and $s(a)\ge e^{-(a+a')}-\varepsilon/2$. Finitely many windows cover a compact interval, beyond which monotonicity suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(b)]
Choose $b_0,b_1$ enclosing the set given by Lemma~\ref{lem:taub} and $\theta$ small. By Lemmas~\ref{lem:comp}(i) and~\ref{lem:bounds}, the hypotheses of Lemma~\ref{lem:taub} hold for $s=S(\cdot,x)$, $x\in\mathcal{B}$, and $T=T_N$; the undiscounted upper bound follows by letting $\beta\to0$. The same bounds pass to the average of $S$ over $\Gamma$ conditioned on $\mathcal{B}$, which has positive mass because of $\varrho$, by sandwiching $S$ between step functions on a fine time grid (\lean{Analytic/\allowbreak{}Avg.lean}). The transfer of Section~\ref{sec:dyn} completes the proof (\lean{Analytic/\allowbreak{}LawFixed.lean}, \lean{Assembly.lean}).
\end{proof}

\appendix
\section{Correspondence with the Lean formalization}\label{app:lean}

The Lean formalization is available at the commit cited in~\cite{Repo}. It uses Lean v4.36.0, Mathlib at commit \texttt{fc4f59e5\allowbreak{}77feb1a4\allowbreak{}956671bc\allowbreak{}04ac18aa\allowbreak{}af8cd842} and the Tau Ceti library at commit \texttt{d91980bd\allowbreak{}c255e6e5\allowbreak{}0506be14\allowbreak{}7ad9bcb8\allowbreak{}8eb9fcc0}, and consists of 39,688 lines in 147 files. The file \lean{Challenge.\allowbreak{}lean} contains the definitions and the statement of Theorem~\ref{thm:main} and imports only Mathlib. A copy of this file accompanies the paper as an ancillary file. The full proof, in \lean{Solution.\allowbreak{}lean} and in the modules under \lean{MeanFieldKramers}, is too large to be attached and is found at the cited commit.

The script \lean{scripts/\allowbreak{}verify.\allowbreak{}sh} of the repository confirms that all dependencies are at their pinned commits, builds the project, and runs \lean{lake comparator}. This tool checks that the proof establishes the theorem stated in \lean{Challenge.\allowbreak{}lean} and depends on no axioms other than \lean{propext}, \lean{Classical.\allowbreak{}choice} and \lean{Quot.\allowbreak{}sound}. By default the script has the proof replayed through Lean's kernel and through the independent kernel \lean{con-ron} bundled with the toolchain. The check was run in this default mode on 2 January 2027. The module \lean{Sanity} contains checks on the definitions. It is built with the project and lies outside the comparison.

Table~\ref{tab:lean} lists, for each numbered statement, some of the Lean declarations that express or prove it. The main theorem lies in the namespace \lean{MeanFieldKramers} and the declarations from \lean{Challenge} in \lean{MeanFieldKramers.\allowbreak{}Model}. The others lie in the namespace named after their directory, such as \lean{MeanFieldKramers.\allowbreak{}Framework}, some of those under \lean{Analytic} in its subnamespace \lean{Sep}. The ancillary file \lean{correspondence.\allowbreak{}csv} gives the full names, line numbers and further declarations. In that file, \emph{direct} means that the declaration states the same fact, \emph{weakening} that the paper states less than the declaration, and \emph{composition} that the fact follows from the listed declarations by elementary steps.

{\small\setlength{\extrarowheight}{2pt}
\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{0.47\textwidth}>{\raggedright\arraybackslash}p{0.29\textwidth}@{}}
\caption{Numbered statements and the corresponding Lean declarations.}\label{tab:lean}\\
\toprule
Paper & Lean declarations & Files \\
\midrule
\endfirsthead
\toprule
Paper & Lean declarations & Files \\
\midrule
\endhead
\bottomrule
\endfoot
Definition~\ref{def:ham} & \lean{H}, \lean{gibbs}, \lean{Solves}, \lean{IsDiffusion}, \lean{emp} & Challenge \\
Definition~\ref{def:F} & \lean{freeEnergy}, \lean{IsCritical} & Challenge \\
Definition~\ref{def:set} & \lean{Valid}, \lean{Cls}, \lean{sobDist}, \lean{dist}, \lean{IsCircle} & Challenge \\
Definition~\ref{def:lin} & \lean{B}, \lean{A}, \lean{IsFredholmDet}, \lean{weight}, \lean{IsUnstableRate} & Challenge \\
Assumption~\ref{ass:morse} & \lean{Morse}, \lean{IsMin} & Challenge \\
Definition~\ref{def:well} & \lean{barrier}, \lean{well}, \lean{gates}, \lean{T}, \lean{hitTime} & Challenge \\
Theorem~\ref{thm:main} & \lean{eyring\_\allowbreak{}kramers\_\allowbreak{}law}, \lean{WellDefined}, \lean{LawAt} & Solution, Challenge \\
Lemma~\ref{lem:comp} & \lean{dynamics}, \lean{Drift.\allowbreak{}occ\_\allowbreak{}survival\_\allowbreak{}le}, \lean{Drift.\allowbreak{}sub\_\allowbreak{}le\_\allowbreak{}laplace\_\allowbreak{}survival}, \lean{Drift.\allowbreak{}le\_\allowbreak{}laplace\_\allowbreak{}survival} & Stochastic/\allowbreak{}Dynamics, Stochastic/\allowbreak{}Hitting \\
Lemma~\ref{lem:solver} & \lean{solver}, \lean{calculus} & Analytic/\allowbreak{}Solver, Analytic/\allowbreak{}Calculus \\
Lemma~\ref{lem:smooth} & \lean{smoothing} & Analytic/\allowbreak{}Smoothing \\
Lemma~\ref{lem:ld} & \lean{exists\_\allowbreak{}majorant}, \lean{isMajorized\_\allowbreak{}of\_\allowbreak{}lt}, \lean{exists\_\allowbreak{}fe\_\allowbreak{}gap}, \lean{isClosed\_\allowbreak{}fe\_\allowbreak{}le} & Framework/\allowbreak{}Gibbs, Stochastic/\allowbreak{}LargeDev \\
Lemma~\ref{lem:dual} & \lean{dl\_\allowbreak{}le}, \lean{dq\_\allowbreak{}le}, \lean{exists\_\allowbreak{}sd\_\allowbreak{}lt}, \lean{cont\_\allowbreak{}sobDist} & Framework/\allowbreak{}Dual, Framework/\allowbreak{}Sob \\
Definition~\ref{def:mode} & \lean{IsMode}, \lean{Stab}, \lean{Stable}, \lean{Saddle1} & Framework/\allowbreak{}Defs \\
Proposition~\ref{prop:spec} & \lean{spectrumAt}, \lean{exists\_\allowbreak{}fdet}, \lean{EigenExp.\allowbreak{}hasFDet}, \lean{Pencil.\allowbreak{}exists\_\allowbreak{}crit}, \lean{Pencil.\allowbreak{}unique} & Framework/\allowbreak{}Spectrum, Framework/\allowbreak{}Spec, Analytic/\allowbreak{}Fredholm, Framework/\allowbreak{}Pencil \\
Lemma~\ref{lem:stab} & \lean{exists\_\allowbreak{}Ks}, \lean{exists\_\allowbreak{}coercive\_\allowbreak{}add\_\allowbreak{}rankOne}, \lean{tprod\_\allowbreak{}add\_\allowbreak{}rankOne\_\allowbreak{}eq\_\allowbreak{}neg}, \lean{mode\_\allowbreak{}unique} & Framework/\allowbreak{}Ks, Analytic/\allowbreak{}Inertia, Analytic/\allowbreak{}Fredholm, Landscape/\allowbreak{}Hess \\
Proposition~\ref{prop:geo} & \lean{geometry}, \lean{wellGeom}, \lean{IsPhase} & Landscape/\allowbreak{}Geometry, Framework/\allowbreak{}Defs \\
Lemma~\ref{lem:red} & \lean{exists\_\allowbreak{}split}, \lean{Red}, \lean{Red.\allowbreak{}pen\_\allowbreak{}ge}, \lean{Red.\allowbreak{}fe\_\allowbreak{}mx\_\allowbreak{}rlx\_\allowbreak{}le}, \lean{Red.\allowbreak{}G\_\allowbreak{}rem} & Landscape/\allowbreak{}Split, Landscape/\allowbreak{}Reduce \\
Lemma~\ref{lem:local} & \lean{exists\_\allowbreak{}isol}, \lean{exists\_\allowbreak{}coer}, \lean{exists\_\allowbreak{}coer\_\allowbreak{}stable}, \lean{exists\_\allowbreak{}multi}, \lean{exists\_\allowbreak{}sad} & Landscape/\allowbreak{}Pin, Landscape/\allowbreak{}Local \\
Lemma~\ref{lem:level} & \lean{level\_\allowbreak{}cases}, \lean{joined\_\allowbreak{}of\_\allowbreak{}cls}, \lean{Sad.\allowbreak{}fixed} & Landscape/\allowbreak{}Level, Landscape/\allowbreak{}Tube \\
\eqref{eq:expand} & \lean{fe\_\allowbreak{}expand} & Landscape/\allowbreak{}Var \\
Proposition~\ref{prop:gauss} & \lean{gauss}, \lean{GaussAt}, \lean{gaussInt} & Framework/\allowbreak{}Gauss, Framework/\allowbreak{}Defs \\
Lemma~\ref{lem:fixed} & \lean{exists\_\allowbreak{}apx}, \lean{det\_\allowbreak{}stab}, \lean{exists\_\allowbreak{}coer}, \lean{exists\_\allowbreak{}ubound}, \lean{grid\_\allowbreak{}bound} & Framework/\allowbreak{}Coer, Framework/\allowbreak{}Diag, Framework/\allowbreak{}Bnd2, Framework/\allowbreak{}Grid \\
Lemma~\ref{lem:avg} & \lean{LPh.\allowbreak{}gph}, \lean{exists\_\allowbreak{}lph}, \lean{LPh.\allowbreak{}err}, \lean{Tube.\allowbreak{}avg}, \lean{Tube.\allowbreak{}red} & Framework/\allowbreak{}Ph4, Framework/\allowbreak{}Lest2, Framework/\allowbreak{}Avg, Framework/\allowbreak{}Red2 \\
Proposition~\ref{prop:quasi} & \lean{quasimode}, \lean{IsQuasi} & Framework/\allowbreak{}Quasi, Framework/\allowbreak{}Defs \\
Lemma~\ref{lem:cut} & \lean{exists\_\allowbreak{}sep}, \lean{cutoffs}, \lean{IsCutoff} & Framework/\allowbreak{}Cutoff, Framework/\allowbreak{}Defs \\
Lemma~\ref{lem:coord} & \lean{exists\_\allowbreak{}loc}, \lean{Loc}, \lean{Lm\_\allowbreak{}eq}, \lean{jet\_\allowbreak{}frame}, \lean{isCircle\_\allowbreak{}of\_\allowbreak{}mode} & Framework/\allowbreak{}Loc, Framework/\allowbreak{}Lin, Framework/\allowbreak{}Frame \\
Lemma~\ref{lem:core} & \lean{core\_\allowbreak{}pt}, \lean{core\_\allowbreak{}sand} & Framework/\allowbreak{}Core, Framework/\allowbreak{}Sand \\
Lemma~\ref{lem:glue} & \lean{exists\_\allowbreak{}lay}, \lean{Lay.\allowbreak{}Ok}, \lean{glue}, \lean{Lay.\allowbreak{}Ok.\allowbreak{}energy}, \lean{Lay.\allowbreak{}Ok.\allowbreak{}mass\_\allowbreak{}lim} & Framework/\allowbreak{}LayEx, Framework/\allowbreak{}Lay, Framework/\allowbreak{}Glue, Framework/\allowbreak{}Lim \\
Proposition~\ref{prop:sep} & \lean{separation}, \lean{SeparationAt}, \lean{Setup.\allowbreak{}first}, \lean{Setup.\allowbreak{}second} & Analytic/\allowbreak{}Separation, Framework/\allowbreak{}Defs \\
Lemma~\ref{lem:poin} & \lean{poin\_\allowbreak{}of\_\allowbreak{}osc}, \lean{Gam.\allowbreak{}poin}, \lean{poin\_\allowbreak{}cfg}, \lean{exists\_\allowbreak{}poin\_\allowbreak{}ham} & Analytic/\allowbreak{}Poincare, Analytic/\allowbreak{}Particles, Analytic/\allowbreak{}MeanField \\
Lemma~\ref{lem:field} & \lean{exists\_\allowbreak{}conc}, \lean{Fld.\allowbreak{}Ok.\allowbreak{}swap}, \lean{Fld.\allowbreak{}Ok.\allowbreak{}gdot\_\allowbreak{}U\_\allowbreak{}le}, \lean{exists\_\allowbreak{}setup}, \lean{Setup} & Analytic/\allowbreak{}Conc, Analytic/\allowbreak{}Disint, Analytic/\allowbreak{}Setup \\
Lemma~\ref{lem:desc} & \lean{exists\_\allowbreak{}desc}, \lean{step\_\allowbreak{}le}, \lean{Land.\allowbreak{}desc\_\allowbreak{}grad}, \lean{exists\_\allowbreak{}desc\_\allowbreak{}sad}, \lean{exists\_\allowbreak{}desc\_\allowbreak{}out} & Analytic/\allowbreak{}Descent, Analytic/\allowbreak{}Geo, Analytic/\allowbreak{}Wells \\
Lemma~\ref{lem:inwell} & \lean{exists\_\allowbreak{}slice}, \lean{exists\_\allowbreak{}core}, \lean{dbl\_\allowbreak{}of\_\allowbreak{}quad}, \lean{exists\_\allowbreak{}ocore}, \lean{exists\_\allowbreak{}well} & Analytic/\allowbreak{}Geo, Analytic/\allowbreak{}Shift, Analytic/\allowbreak{}Orbit \\
Lemma~\ref{lem:transfer} & \lean{Cmp.\allowbreak{}transfer}, \lean{Setup.\allowbreak{}exists\_\allowbreak{}rest}, \lean{Setup.\allowbreak{}exists\_\allowbreak{}glob} & Analytic/\allowbreak{}Transfer, Analytic/\allowbreak{}Global \\
Proposition~\ref{prop:lyap} & \lean{lyapunov}, \lean{Lyapunov} & Stochastic/\allowbreak{}Lyapunov, Framework/\allowbreak{}Defs \\
Lemma~\ref{lem:lyapcore} & \lean{Dat.\allowbreak{}Ok.\allowbreak{}coercive}, \lean{rat\_\allowbreak{}sub\_\allowbreak{}le}, \lean{Dat.\allowbreak{}Ok.\allowbreak{}diss}, \lean{Dat.\allowbreak{}Ok.\allowbreak{}stat\_\allowbreak{}le}, \lean{Dat.\allowbreak{}Ok.\allowbreak{}core} & Stochastic/\allowbreak{}Coercive, Stochastic/\allowbreak{}Weight, Stochastic/\allowbreak{}Dissip, Stochastic/\allowbreak{}LyapCore \\
Lemma~\ref{lem:trunc} & \lean{exists\_\allowbreak{}phases}, \lean{Phases} & Stochastic/\allowbreak{}Lyapunov \\
Lemma~\ref{lem:conf} & \lean{gen\_\allowbreak{}smin}, \lean{ev\_\allowbreak{}fam}, \lean{conf\_\allowbreak{}spec}, \lean{conf} & Stochastic/\allowbreak{}Soft, Stochastic/\allowbreak{}Lyapunov \\
Lemma~\ref{lem:mix} & \lean{gap\_\allowbreak{}of\_\allowbreak{}ker}, \lean{Mode.\allowbreak{}resolvent}, \lean{Mode.\allowbreak{}ev\_\allowbreak{}perp}, \lean{Mode.\allowbreak{}main}, \lean{Mode.\allowbreak{}ret} & Analytic/\allowbreak{}Mix \\
Lemma~\ref{lem:bounds} & \lean{bootstrap}, \lean{assembly} & Analytic/\allowbreak{}Core, Analytic/\allowbreak{}Assembly \\
Lemma~\ref{lem:taub} & \lean{tauberian}, \lean{survClose\_\allowbreak{}of\_\allowbreak{}bounds}, \lean{controlled\_\allowbreak{}wint}, \lean{controlled\_\allowbreak{}window} & Analytic/\allowbreak{}Tauberian, Analytic/\allowbreak{}SurvClose \\
\end{longtable}
}

The formal statements differ from those in the text in the following respects.

\emph{Free energy and classes.} The entropy term of $F$ is the Kullback--Leibler divergence from normalized Lebesgue measure, as in Definition~\ref{def:F}. The setting is selected by a Boolean field of the model, and $\cQ$ is a quotient type in both settings. The free energy of a class is defined as the infimum of $F$ over its members, and the field \lean{F\_\allowbreak{}cls} of \lean{GeometryAt} records that it equals $F$ at each member. The distance $\ns{\nu-\mu}$ is computed from the cosine and sine coefficients. Inside the proof, $F$ is often handled as a real number on measures of finite entropy, and differences of measures appear only through their pairings with functions and kernels.

\emph{Determinants and rates.} A finite-dimensional subspace of $(\ker B)^\perp$ is given by a basis, and the determinant of the compression is the determinant of the matrix of $\ip{e_i}{Be_j}$ divided by that of the Gram matrix. The limit over such subspaces is the Fredholm determinant in the sense of Gohberg and Krein. The unstable rate is defined in the weak form of Definition~\ref{def:lin}. The values of $\det B$ and $\lambda_s$ used in $T_N$ are selected by \lean{Classical.\allowbreak{}epsilon}, and at a gate $s$ they are computed at the chosen representative \lean{s.\allowbreak{}out}, to which Theorem~\ref{thm:main}(a) and Proposition~\ref{prop:geo}(a), (d) also refer in Lean.

\emph{The diffusion.} Configurations are points of the covering space. The diffusion is a continuous pathwise solution of the integral form of the equation, driven by independent one-dimensional Brownian motions. Theorem~\ref{thm:main}(b) quantifies over all such realizations on probability spaces in the universe \lean{Type}; the conclusion depends only on the law. The mean of $\tau$ is a Lebesgue integral in $[0,\infty]$, and the bound on the survival function is required at each $t\ge0$. Functions on $(\T^d)^N$ are $2\pi$-periodic functions on the covering space.

\emph{Resolvents and large deviations.} The formal solver behind Lemma~\ref{lem:solver} applies to every smooth Hamiltonian on every flat torus and also to $\beta=0$ when $q$ is not identically zero. This is how it is used on $\T^d$ in Section~\ref{sec:lin}. In Lemma~\ref{lem:ld}, lower semicontinuity is the closedness of sublevel sets, and the upper bound produces a nonnegative majorant of the indicator of $\{\mu_x\in\mathcal{K}\}$ whose integral against $\Gamma$ is at most $Ke^{-Na}$.

\emph{Linearization and Gaussian integrals.} In Lemma~\ref{lem:stab} the stabilized operator acts on all of $L^2(\mu)$: $K$ is compressed to $(\ker B)^\perp$ and extended by zero on constants and on $\R k$. The features of Lemma~\ref{lem:red} are indexed by pairs of a frequency and a choice between cosine and sine, and $G(\theta)$ is defined as $F_\theta(\rho_\theta)$. Part~(ii) of Lemma~\ref{lem:fixed} appears in Lean in the shifted frame, in the form of Proposition~\ref{prop:gauss}(ii). Part~(iv) also assumes integrability of the integrand. The identity of Lemma~\ref{lem:avg} is stated with integrals against $\mu^{\otimes N}$ and the extra factor $e^{-\frac N2\ip{\mu_x-\mu}{W(\mu_x-\mu)}}$ on both sides, which is the same identity multiplied by $e^{NF(\mu)}$.

\emph{The quasimode.} The cutoffs around balls in Lemma~\ref{lem:cut} are recorded only through the bound on $\abs{\nabla\chi}^2+\abs{L\chi}$. Lemma~\ref{lem:glue} summarizes a construction spread over several modules: a structure collects the requirements on the radius, widths and cutoffs, and separate theorems establish each property of Proposition~\ref{prop:quasi} for the glued function.

\emph{Spectral separation.} The estimates of Lemmas~\ref{lem:inwell} and~\ref{lem:transfer} are stated for an arbitrary continuous invariant majorant of $e^{-NG}\abs{\nabla v}^2$ on the support of $\psi'$. The penalty in Lemma~\ref{lem:transfer} is a cutoff supported within distance $r$ of $\mathcal{X}$. Several of these lemmas are proved for an abstract coupling of a torus with a Euclidean space.

\emph{Confinement.} Proposition~\ref{prop:lyap} requires $\Xi$ only to be of class $C^3$, and $\Xi$ need not be invariant. The analysis of Section~\ref{sec:lyap} is carried out on sequences of Fourier coefficients, and the estimates of Lemma~\ref{lem:trunc} on $\Psi_J$ hold for all Hermitian sequences with zero constant term and coefficients bounded by $2$. Lemma~\ref{lem:conf} combines the construction of $\Xi$ with the choice of its parameters.

\emph{Passage to the law.} Lemma~\ref{lem:mix} is formulated for a vector space with a symmetric bilinear form. Lemma~\ref{lem:bounds} combines two theorems at fixed $N$, whose hypotheses are collected in the structure \lean{Fixed}, with the verification of these hypotheses for large $N$ in \lean{assembly}. In Lemma~\ref{lem:taub} the lower bound on the mean concerns the Bochner integral of $s$, which is $0$ for a nonintegrable function.

\emph{Libraries.} The proof builds on Mathlib and on the Tau Ceti library (\url{https://github.com/TauCetiProject/TauCeti}), both unmodified dependencies distributed under the Apache License 2.0. From Tau Ceti it uses results on Fourier analysis on the torus, compact self-adjoint operators, Gaussian measures, Brownian motion, independence, hitting times, Kullback--Leibler divergence and empirical measures, together with a few auxiliary analytic facts. The Tau Ceti project has not reviewed or endorsed this work.

\section*{Statement on the use of AI}

This work was produced by AI agents in a multi-agent proof search set up by the submitter, who is responsible for its publication. No human mathematical contribution is claimed. Dates below are in US Eastern time.

\emph{Discovery and proof.} On 31 December 2026 an agent running on Grok was exploring cases left open by an earlier unpublished draft from the same search, which treated the prefactor for the continuous Curie--Weiss model on the line by another method and used the form of the formula with determinants of the flat Hessian. The present proof takes no result from that draft. Before designing its proof, the agent screened the literature. Its log records that it found exponential rates in~\cite{Ban26,Mon25,GS20}, formal prefactors in~\cite{LSG24}, a Gaussian toy model in~\cite{Mon26}, and a spectral strategy for gradient systems in Hilbert space in~\cite{BDG26}. It then designed the proof, with spectral separation through an auxiliary Gaussian field, Gaussian integrals by Hubbard--Stratonovich domination and phase-fixed coordinates on circles, and wrote an informal account on the same day. That account also draws on~\cite{BBD25,Mon26b}. The log does not record how much of each work was read. The credits for the borrowed ideas are given in Section~\ref{sec:intro}.

\emph{Formalization.} On 1 January 2027 a team of four agents running on Grok wrote the Lean proof. They replaced the route of the informal account, which used Dirichlet eigenfunctions and capacities, by the route through resolvents with smooth killing presented here. On 2 January 2027 another agent running on Grok divided the proof into modules, renamed namespaces and the theorem, assembled the sanity checks and wrote the documentation of the repository.

\emph{Literature search.} AI agents searched the literature on 31 December 2026 and 1 and 2 January 2027. The search covered arXiv, including recent papers of the authors cited here; Zenodo, Hexagon, the Palomar registry, HAL, aiXiv, alphaXiv, Diderot, rStation, World Research State, Left to Solve and other collections of AI-produced proofs; DataCite, MathOverflow and the web; an index of public proof repositories and GitHub; citing works in OpenAlex and Semantic Scholar; and the web pages of most authors of the closest work. The only work found citing~\cite{Mon26} concerns neural networks. The public Lean formalizations of Eyring--Kramers asymptotics that were found treat diffusions in fixed dimension. The last check, on 2 January 2027, covered arXiv, GitHub, Hexagon, Zenodo, rStation, DataCite, Crossref, HAL, the Palomar registry, aiXiv, alphaXiv, indexes of recent preprints and proof repositories, and the web. It found no claim of the result and no new version of the source papers. The works~\cite{DG86,DG89} were available only through zbMATH and later accounts, only excerpts of~\cite{DG87} were read, and~\cite{BGL14,BAB90} are cited through later works, as indicated in the text. Where an arXiv version is given in the bibliography, theorem and equation numbers refer to it. Semantic Scholar was partly unavailable, most scans read only titles and abstracts, and the search cannot exclude unpublished work.

\emph{Review.} Separate AI reviewers checked fidelity to the sources and novelty. Five further AI agents, independent of those that wrote the proof, each examined one of fidelity, vacuity, soundness, generality and style, and all accepted the proof on 1 January 2027 in its form before packaging. Two more AI agents checked the citations and documentation of the repository. No human expert has reviewed this work.

\emph{Writing.} On 2 January 2027 an agent running on Grok wrote this paper from the Lean proof, and checked its statements against the formalization.

\end{document}